\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm,amsfonts,mathtools,amscd}
\usepackage{enumitem}
\usepackage{tikz-cd}
\usepackage{microtype}
\usepackage[a4paper,margin=22mm]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\setlist[enumerate,1]{label={\upshape(\arabic*)},leftmargin=*,itemsep=2pt}
\setlist[enumerate,2]{label={\upshape(\alph*)}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\newtheorem{problem}[theorem]{Problem}
\newtheorem{theoremi}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{setting}[theorem]{Setting}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newenvironment{organization}{\par\medskip\noindent\textbf{Organization.}\ }{\par}
\newenvironment{conventions}{\par\medskip\noindent\textbf{Conventions and notation.}\ }{\par}
\newenvironment{aiuse}{\par\medskip\noindent\textbf{Use of AI.}\ }{\par}

\newcommand{\kfield}{k}
\newcommand{\CC}{\mathcal{C}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\UU}{\mathcal{U}}
\newcommand{\VV}{\mathcal{V}}
\newcommand{\XX}{\mathcal{X}}

\DeclareMathOperator{\domdim}{dom.dim}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\gl}{gl.dim}
\newcommand{\op}{\mathrm{op}}
\DeclareMathOperator{\Kernel}{Ker}
\DeclareMathOperator{\Cokernel}{Coker}
\DeclareMathOperator{\Image}{Im}
\DeclareMathOperator{\moduleCategory}{\mathsf{mod}}
\renewcommand{\mod}{\moduleCategory}
\DeclareMathOperator{\Mod}{\mathsf{Mod}}
\DeclareMathOperator{\proj}{\mathsf{proj}}
\DeclareMathOperator{\refl}{\mathsf{ref}}
\DeclareMathOperator{\add}{\mathsf{add}}
\DeclareMathOperator{\ind}{\mathsf{ind}}
\DeclareMathOperator{\rd}{\mathsf{ref}\text{-}\mathsf{dense}}
\newcommand{\Iref}{I_{\mathsf{ref}}}
\newcommand{\emin}{e_{\min}}
\newcommand{\rmin}[1]{{#1}_{\min}}
\newcommand{\Amin}{\rmin{A}}
\newcommand{\leref}{\leq_{\mathsf{ref}}}

\title[Reflexive equivalence and reflexive-minimal algebras]
{Reflexive equivalence and reflexive-minimal algebras}
\author[H. Enomoto]{Haruhisa Enomoto}
\address{Parakeet Inc., Japan}
\email{haruhisa.enomoto.math@gmail.com}
\date{\today}

\begin{document}

\begin{abstract}
Let $A$ be a finite-dimensional algebra over a field. A finite-dimensional
algebra $B$ over the same field is called reflexively equivalent to $A$ if
their categories of reflexive modules are equivalent. We prove that there
is a basic algebra $A_{\min}$, unique up to isomorphism, such that $B$ is
reflexively equivalent to $A$ if and only if
$B\cong\operatorname{End}_{A_{\min}}(A_{\min}\oplus X)$ for some reflexive
$A_{\min}$-module $X$. Moreover, we compute $A_{\min}$ explicitly. We
extend these results to module-finite algebras over henselian local rings
of dimension at most one under a dominant dimension condition at minimal
primes. We also introduce reflexive modules over additive categories and
prove that taking reflexive modules is idempotent: the reflexive modules
over the category of reflexive modules form an equivalent category. As an
application, we show that reflexive equivalence classes of algebras with
finitely many indecomposable reflexive modules correspond bijectively to
Morita equivalence classes of algebras whose reflexive modules are
projective.
\end{abstract}

\maketitle
\begingroup
\footnotesize
\setcounter{tocdepth}{2}
\tableofcontents
\endgroup

\section{Introduction}
\label{sec:introduction}

Let $A$ be a finite-dimensional algebra over a field $\kfield$. For a
right $A$-module $M$, put $M^*=\Hom_A(M,A)$. We say that $M$ is
\emph{reflexive} if the canonical evaluation $M\to M^{**}$ is an
isomorphism \cite{AB}, and we denote by $\refl A$ the additive category of
finite-dimensional reflexive right $A$-modules. Two finite-dimensional
$\kfield$-algebras $A$ and $B$ are called \emph{reflexively equivalent} if
$\refl A\simeq\refl B$ as $\kfield$-linear additive categories.

Morita equivalent algebras are clearly reflexively equivalent, and there
are many more examples. For instance, take any $X\in\refl A$. Then $A$ and
$\End_A(A\oplus X)$ are reflexively equivalent
(Corollary~\ref{cor:enlargement}), and we call $\End_A(A\oplus X)$ an
\emph{enlargement} of $A$. If $X$ is indecomposable and nonprojective,
then $\End_A(A\oplus X)$ has one more simple module than $A$, so it is not
Morita equivalent to $A$. Thus it is natural to ask the following.
\begin{question}\label{q:classification}
When are two finite-dimensional $\kfield$-algebras reflexively equivalent?
How can one describe all algebras in a reflexive equivalence class?
\end{question}
In this paper, we give a complete answer to these questions. To state it,
we use the order on Morita equivalence classes given by enlargements. We denote by
$[A]$ the Morita equivalence class of $A$, and write
\[
[A]\leref[B]
\quad\Longleftrightarrow\quad
B\text{ is Morita equivalent to }\End_A(A\oplus X)
\text{ for some }X\in\refl A.
\]
Then $\leref$ is a partial order on Morita equivalence classes of finite-dimensional
$\kfield$-algebras, and two algebras are reflexively equivalent if and only
if they have a common upper bound:
\[
\refl A\simeq\refl B
\quad\Longleftrightarrow\quad
\text{there is a finite-dimensional }C\text{ with }
[A]\leref[C]\text{ and }[B]\leref[C]
\]
(Propositions~\ref{prop:reflexive-order} and~\ref{prop:order-descriptions}).
We show that each reflexive equivalence class has the least element with
respect to $\leref$, which can be computed explicitly, and that every
algebra in the class is an enlargement of it. We call $A$
\emph{reflexive-minimal} if $[A]$ is minimal in its reflexive equivalence
class with respect to $\leref$.

The least element is a corner algebra of $A$ determined by simple
modules. Let $A$ be a basic finite-dimensional $\kfield$-algebra, and take
a complete set $e_1,\ldots,e_n$ of primitive orthogonal idempotents of $A$.
We write $S_i=e_iA/e_i\rad A$ and $L_i=Ae_i/(\rad A)e_i$ for the simple
right and left modules, and denote by $\Iref(A)$ the set of indices $i$
such that at least one of
\[
\Hom_A(S_i,A),\quad \Ext^1_A(S_i,A),\quad
\Hom_{A^{\op}}(L_i,A),\quad \Ext^1_{A^{\op}}(L_i,A)
\]
is nonzero. Equivalently, $S_i$ or $L_i$ is a direct summand of the socle
of the first two terms of the minimal injective coresolution of $A_A$ or
of ${}_AA$, respectively (Remark~\ref{rem:socles}). Now we put
$\emin=\sum_{i\in \Iref(A)}e_i$ and $\Amin=\emin A\emin$. If $A$ is
not basic, we put $\Amin=\rmin{B}$ for a basic algebra $B$ Morita
equivalent to $A$. Up to isomorphism, $\Amin$ does not depend on these
choices (Corollary~\ref{cor:minimal}(2)). Our first main result is the
following.

\begin{theoremi}[= Corollary~\ref{cor:minimal}(2) and Theorem~\ref{thm:main-algebra}(1),(2)]
\label{thmi:minimal}
Let $A$ be a basic finite-dimensional $\kfield$-algebra.
\begin{enumerate}
\item The Morita equivalence class $[\Amin]$ is the least element of the reflexive
 equivalence class of $A$ under $\leref$. In particular, $\Amin$ is the
 unique basic reflexive-minimal algebra in this class, up to isomorphism.
\item For a basic finite-dimensional $\kfield$-algebra $B$, we have
 $\refl A\simeq\refl B$ if and only if $\Amin\cong\rmin{B}$.
\item A finite-dimensional $\kfield$-algebra $B$ is reflexively
 equivalent to $A$ if and only if $B\cong\End_{\Amin}(\Amin\oplus X)$ for
 some $X\in\refl\Amin$.
\end{enumerate}
\end{theoremi}

Thus reflexive equivalence classes are parametrized by basic
reflexive-minimal algebras, and the class of $A$ consists of the algebras
$\End_{\Amin}(\Amin\oplus X)$ for $X\in\refl\Amin$. This is an analogue of
Morita theory, where the Morita equivalence class of $A$ consists of the algebras
$\End_B(P)$ for progenerators $P$ over a basic algebra $B$ Morita
equivalent to $A$. In particular, $\Amin$ appears as a corner algebra of
every algebra in its class, and it is the unique basic algebra in the
class with the smallest number of simple modules
(Corollary~\ref{cor:minimal}(2)). Let us see an example.

\begin{example}\label{ex:intro-minimum}
Multiply paths from left to right, and let $A=\kfield Q/(bc,ca)$ and
$B=\kfield Q'/(bc,da)$, where
\[
Q:\quad
\begin{tikzcd}[column sep=large,row sep=small]
1\arrow[r,"a"]&2\arrow[dl,"b"]\\
3\arrow[u,"c"]&
\end{tikzcd}
\qquad
Q':\quad
\begin{tikzcd}[column sep=large,row sep=small]
1\arrow[r,"a"]&2\arrow[d,"b"]\\
4\arrow[u,"d"]&3\arrow[l,"c"]
\end{tikzcd}
\]
We have
$\Iref(A)=\Iref(B)=\{1,3\}$ and
\[
\Amin\cong\rmin{B}\cong\kfield
\left(\begin{tikzcd}[column sep=large,ampersand replacement=\&]
1\arrow[r,shift left,"u"]\&3\arrow[l,shift left,"v"]
\end{tikzcd}\right)/(uv,vu).
\]
The arrows $(u,v)$ are $(ab,c)$ in $\Amin$ and $(ab,cd)$ in $\rmin{B}$.
Thus Theorem~\ref{thmi:minimal}(2) gives $\refl A\simeq\refl B$, although
$A$ and $B$ are not Morita equivalent: they have three and four simple
modules, respectively. Examples~\ref{ex:three-cycle} and~\ref{ex:four-cycle}
give the computations.
\end{example}

Let us explain the idea of the proof. For a subset $T$ of
$\{1,\ldots,n\}$, put $e_T=\sum_{i\in T}e_i$. Then $(-)e_T$ restricts to an
equivalence $\refl A\to\refl(e_TAe_T)$ if and only if the maps
$A\to\End_{e_TAe_T}(Ae_T)$ and $A^{\op}\to\End_{(e_TAe_T)^{\op}}(e_TA)$
given by multiplication are bijective, and we show that this happens
exactly when $\Iref(A)\subseteq T$ (Theorem~\ref{thm:corner}). Hence
$[\Amin]\leref[A]$. To show that $[\Amin]$ is the least element, we prove
that every equivalence $F\colon\refl B\to\refl A$ satisfies
$\emin A\in\add F(B)$. For this, we use simple functors on $\refl A$
(Section~\ref{subsec:least}).

In this second step, we regard $\refl A$ as a ring with several objects.
In general, for an additive category $\CC$, a right $\CC$-module is an
additive functor $\CC^{\op}\to\mathsf{Ab}$; we write $\Mod\CC$ for the
category of right $\CC$-modules and $\mod\CC$ for its subcategory of
finitely presented ones. The conjugate of a right module $F$ is the left
module $F^*(X)=\Hom_{\Mod\CC}(F,\CC(-,X))$, and the conjugate of a left
module is defined dually. We say that $F$ is reflexive if the canonical
map $F\to F^{**}$ is invertible, and define the \emph{reflexive
completion} $\refl\CC$ to consist of the reflexive functors $F$ such that
both $F$ and $F^*$ are finitely presented. Representables give a fully
faithful Yoneda functor $\CC\to\refl\CC$, and evaluation at $A$ identifies
$\refl(\proj A)$ with $\refl A$. We call two additive categories
\emph{reflexively equivalent} if their reflexive completions are
equivalent. Our second main result is that reflexive completion is
idempotent.

\begin{theoremi}[= Theorem~\ref{thm:idempotent}]
\label{thmi:completion}
For every essentially small idempotent-complete additive category $\CC$,
the Yoneda functor induces an equivalence
\[
\refl\CC\xrightarrow{\sim}\refl(\refl\CC).
\]
\end{theoremi}

We call $\CC$ \emph{reflexive-rigid} if its Yoneda functor
$\CC\to\refl\CC$ is an equivalence. By Theorem~\ref{thmi:completion},
reflexive completions are exactly reflexive-rigid categories up to
equivalence, and $\CC\mapsto\refl\CC$ induces a bijection
(Corollary~\ref{cor:category-correspondence})
\begin{equation}\label{eq:intro-category-correspondence}
\frac{\{\text{additive categories}\}}{\text{reflexive equivalence}}
\ \longleftrightarrow\
\frac{\{\text{reflexive-rigid additive categories}\}}{\text{additive equivalence}}.
\end{equation}
where all categories are essentially small, additive and idempotent
complete. In contrast, $\CC\mapsto\mod\CC$ is not idempotent: for
$\CC=\proj\Delta$ with $\Delta=\kfield[x]/(x^2)$, the category
$\mod\CC\simeq\mod\Delta$ has one simple object, whereas $\mod(\mod\CC)$
has two (Example~\ref{ex:completion-vs-mod}).

This categorical viewpoint allows us to describe all algebras of a
reflexive equivalence class at once, as subcategories of one additive
category $\EE$. A subcategory $\CC\subseteq\EE$ is called
\emph{reflexively dense} if $X\mapsto\EE(-,X)|_\CC$ induces an equivalence
$\EE\simeq\refl\CC$, and we denote by $\rd(\EE)$ the poset of reflexively
dense subcategories of $\EE$ under inclusion. For $\EE=\refl A$ with $A$
basic, the greatest element of $\rd(\EE)$ is $\EE$ itself, and the least
element is $\add(\emin A)$ (Theorem~\ref{thm:least}). Morita equivalence classes in
the reflexive equivalence class of $A$ correspond to the orbits of those
reflexively dense subcategories of $\refl A$ that have an additive
generator, under $\kfield$-linear autoequivalences of $\refl A$
(Proposition~\ref{prop:order-orbits}).

Next we consider when $\refl A\simeq\proj\Gamma$ holds for some
finite-dimensional $\kfield$-algebra $\Gamma$. We say that $A$ has
\emph{finite reflexive type} if there are only finitely many isomorphism
classes of indecomposable reflexive $A$-modules; this is exactly the case
when such $\Gamma$ exists (Proposition~\ref{prop:generator}(2)). We call
$A$ \emph{reflexive-rigid} if $\refl A=\proj A$. If $A$ has finite
reflexive type and $\add M=\refl A$, then
$\refl\End_A(M)=\proj\End_A(M)\simeq\refl A$ by
Theorem~\ref{thmi:completion}. Thus $A\mapsto\End_A(M)$ induces a bijection
(Corollary~\ref{cor:finite-correspondence})
\begin{equation}\label{eq:intro-finite-correspondence}
\frac{\left\{\begin{array}{c}
\text{finite-dimensional $\kfield$-algebras}\\
\text{of finite reflexive type}
\end{array}\right\}}{\text{reflexive equivalence}}
\ \longleftrightarrow\
\frac{\left\{\begin{array}{c}
\text{finite-dimensional}\\
\text{reflexive-rigid algebras}
\end{array}\right\}}{\text{Morita equivalence}}.
\end{equation}
Moreover, $A$ has finite reflexive type if and only if its reflexive
equivalence class contains only finitely many Morita equivalence classes
(Proposition~\ref{prop:top}), and the class consists of a single Morita equivalence
class exactly when $\Amin$ is reflexive-rigid
(Corollary~\ref{cor:single-class}). The classification of
reflexive-rigid algebras and the recognition of finite reflexive type are
left as Problems~\ref{prob:ref-proj} and~\ref{prob:finite-reflexive-type}.

Our construction of the reflexive-minimal algebra also works over
commutative Noetherian base rings of dimension at most one. For a
two-sided Noetherian ring $\Lambda$, we denote by $\refl\Lambda$ the
category of finitely generated reflexive right $\Lambda$-modules. Over a
commutative Noetherian ring $R$, we use $R$-linear functors and
equivalences, and define $\leref$ and reflexive-minimality for
module-finite $R$-algebras as above. Since module-finite algebras over a
henselian local ring are semiperfect \cite[p.~88]{Hash}, $\leref$ is a
partial order on their Morita equivalence classes
(Proposition~\ref{prop:reflexive-order}(3)). For a two-sided Noetherian
ring $B$, we write $\domdim B\ge2$ if the first two terms of the minimal
injective coresolution of $B_B$ are projective, and for a prime ideal
$\mathfrak p$ of $R$, we put
$\Lambda_{\mathfrak p}=\Lambda\otimes_RR_{\mathfrak p}$. Our third main
result is the following.

\begin{theoremi}[= Theorem~\ref{thm:local-minimum}(3),(4)]
\label{thmi:local}
Let $(R,\mathfrak m)$ be a commutative henselian Noetherian local ring with
$\dim R\le1$, and let $\Lambda\ne0$ be a module-finite $R$-algebra. Assume
that $\domdim\Lambda_{\mathfrak p}\ge2$ for every minimal prime
$\mathfrak p\ne\mathfrak m$ of $R$ with $\Lambda_{\mathfrak p}\ne0$.
Then the following hold, with $R$-linear reflexive equivalence.
\begin{enumerate}
\item The reflexive equivalence class of $\Lambda$ has a least Morita equivalence
 class under $\leref$, represented by a unique basic reflexive-minimal
 algebra $\Lambda_{\min}$ up to $R$-algebra isomorphism. If $\Lambda$ is
 basic, then $\Lambda_{\min}\cong\emin\Lambda\emin$, where
 $\Iref(\Lambda)$ is defined by the same Hom and $\Ext^1$ conditions on
 simple modules as $\Iref(A)$ above.
\item For every module-finite $R$-algebra $\Gamma$, we have
\[
\refl\Gamma\simeq\refl\Lambda
\quad\Longleftrightarrow\quad
\Gamma\cong\End_{\Lambda_{\min}}(\Lambda_{\min}\oplus X)
\quad\text{for some }X\in\refl\Lambda_{\min}.
\]
\end{enumerate}
\end{theoremi}

The assumption is automatically satisfied if $R$ is Artinian, and also
if $\Lambda_{\mathfrak p}$ is self-injective for every minimal prime
$\mathfrak p\ne\mathfrak m$. In particular, if $R$ is a one-dimensional
domain with fraction field $K$, Theorem~\ref{thmi:local} applies to every
$R$-order in a self-injective $K$-algebra, that is, whenever
$\Lambda\otimes_RK$ is self-injective (Corollary~\ref{cor:local-cases}).
Moreover, the assumption is preserved by $R$-linear reflexive equivalence
(Proposition~\ref{prop:localization}). We prove
Theorem~\ref{thmi:local} as Theorem~\ref{thm:local-minimum} for $R$ of
arbitrary dimension, but there the assumption forces
$\dim(R/\operatorname{ann}_R\Lambda)\le1$.

The situation is different in higher dimensions. For
$R=\kfield[[x,y,z]]$, the reflexive equivalence class of $R$ contains $R$
and $\End_R(M)$ for some reflexive $R$-module $M$. These are
nonisomorphic local algebras, and both are basic and reflexive-minimal,
so the class has no least Morita equivalence class; correspondingly, $\rd(\refl R)$
has two minimal elements (Example~\ref{ex:no-least-ring}). Moreover, for a
Hom-finite additive category, minimal reflexively dense subcategories
may not exist at all (Theorem~\ref{thm:nilpotent}).

\begin{remark}\label{rem:related-work}
Let us compare our results with previous work.
\begin{itemize}
\item For an idempotent $e\in A$, Fuller \cite[Theorem~4]{Ful} and
 Cunningham, Rutter and Turnidge \cite[Theorem~2.6]{CRT} characterize the
 bijectivity of the map $A\to\End_{eAe}(Ae)$ by the vanishing of Hom and
 first extensions from the simple right modules annihilated by $e$ into
 $A_A$, and Fuller identifies the smallest corner for which this map is
 bijective \cite[p.~661]{Ful}. Our set $\Iref(A)$ is the union of the
 index sets given by this criterion for $A$ and for $A^{\op}$. Our new
 point is that $\Amin$ is the least among all algebras reflexively
 equivalent to $A$, not only among the corner algebras of $A$.
\item The Morita--Tachikawa correspondence \cite{Mor,Tac}, in the form
 recalled in \cite[Theorem~4.1 and Proposition~4.2]{Han}, describes the
 finite-dimensional algebras $A$ with $\domdim A\ge2$ as $\End_B(G)$ for
 generator-cogenerators $G\in\mod B$, with $\refl A\simeq\mod B$. We
 recover this description from Theorem~\ref{thmi:minimal}: in this case,
 $\Amin$ is the endomorphism algebra of a basic additive generator of
 $\add(B\oplus DB)$ (Corollary~\ref{cor:module-minimum}).
\item Hanihara \cite[Theorem~6.3]{Han} describes reflexively equivalent
 algebras as endomorphism algebras of generator-cogenerators in the
 maximal exact structure on the category of reflexive modules, under the
 assumption that the first two terms of the minimal injective
 coresolutions of the right and left regular modules have projective
 dimension at most one. Theorem~\ref{thmi:minimal} does not need such an
 assumption.
\item Over a normal domain $R$, Iyama and Reiten describe the equivalences
 between the categories of those modules over $R$-algebras that are
 reflexive as $R$-modules \cite[Proposition~2.4(2)]{IR}. There
 reflexivity is defined by $\Hom_R(-,R)$, while ours is defined by
 $\Hom_A(-,A)$.
\item Theorem~\ref{thmi:completion} is an additive analogue of the
 idempotence of Isbell's reflexive completion of a category, which uses
 all presheaves \cite[Corollary~9.4]{AL}; in our setting we require $F$
 and $F^*$ to be finitely presented.
\end{itemize}
\end{remark}

\begin{organization}
Section~\ref{sec:completion} proves Theorem~\ref{thmi:completion}
and studies reflexively dense subcategories and the order $\leref$.
Section~\ref{sec:minimal} proves Theorem~\ref{thmi:minimal} and gives
worked computations. Section~\ref{sec:applications} describes the
reflexive equivalence classes whose reflexive completions are module
categories (Corollary~\ref{cor:module-minimum}), proves Theorem~\ref{thmi:local}, and computes
examples over discrete valuation rings. It also gives examples in which
least or minimal reflexively dense subcategories do not exist.
Section~\ref{sec:rigid} relates finite reflexive type to
reflexive-rigidity and formulates Problems~\ref{prob:ref-proj}
and~\ref{prob:finite-reflexive-type}.
Appendix~\ref{sec:nilpotent} proves Theorem~\ref{thm:nilpotent}, which is
used in Example~\ref{ex:nilpotent-boundary}.
\end{organization}

\begin{conventions}
Categories are essentially small, additive and idempotent complete.
Subcategories are full, replete, additive and closed under direct summands.
Modules are right modules unless specified otherwise, and a \emph{finite}
module is a finitely generated module. We use the notation
$\Mod\CC$, $\mod\CC$, $\refl\CC$ and $\refl A$ of Section~\ref{subsec:conjugates}.
Linear structures and finiteness hypotheses are stated in each section;
equivalences preserve the specified scalars. We reserve
$D=\Hom_\kfield(-,\kfield)$ for vector space duality, which differs from
the conjugate $(-)^*$. Write $\add X$ for finite direct sums and summands,
and $\ind\CC$ for the set of isomorphism classes of indecomposable objects.
We identify indecomposable
objects with their isomorphism classes when using set notation.
Endomorphisms are multiplied by composition, $fg=f\circ g$.
Products of paths in quiver presentations are written from left to right.
In module diagrams, the label $i$ denotes $S_i$, and radical layers are
displayed from top to bottom.
\end{conventions}

\begin{aiuse}
The results and proofs were developed by GPT-6-Astra in research directed by
the author, and the first drafts of the manuscript were written by
GPT-6-Astra. Claude Opus~5.5 revised the manuscript under the author's
direction. The author set the structure and much of the wording of the
present text. The author is responsible for the mathematical content and the
final manuscript.
\end{aiuse}

\section{Reflexive completion}
\label{sec:completion}

In this section $R$ denotes a commutative ring. For $R$-linear categories,
all functors and equivalences between them are $R$-linear; the general
additive case is $R=\mathbb Z$. In applications to $\kfield$-algebras we
use $R=\kfield$.
We construct $\refl\CC$ and prove that the Yoneda functor
$\refl\CC\to\refl(\refl\CC)$ is an equivalence. For a subcategory
$\CC\subseteq\UU\subseteq\refl\CC$, we give a criterion for the functor
$Y\mapsto\Hom_{\refl\CC}(-,Y)|_\UU$ to induce an equivalence
$\refl\CC\to\refl\UU$.

\subsection{Conjugate modules}
\label{subsec:conjugates}

A \emph{right $\CC$-module} is an additive functor
$\CC^{\op}\to\mathsf{Ab}$, and $\Mod\CC$ denotes the abelian category of
right $\CC$-modules. If $\CC$ is $R$-linear, every additive functor has
the canonical $R$-action $r x=F(r1_X)(x)$ on $F(X)$; with these actions it
is an $R$-linear functor to $\Mod R$. Natural transformations respect
these actions. Thus additive functors to abelian groups and $R$-linear
functors to $R$-modules give the same module category.
Left $\CC$-modules are right $\CC^{\op}$-modules.  For
$X\in\CC$ put $P_X=\CC(-,X)\in\Mod\CC$ and $P^X=\CC(X,-)\in\Mod\CC^{\op}$.
By the Yoneda lemma $\Hom_{\Mod\CC}(P_X,F)\cong F(X)$, and since $\CC$ is
idempotent complete, $X\mapsto P_X$ identifies $\CC$ with the category of
finitely generated projective right $\CC$-modules.  A right $\CC$-module $F$
is \emph{finitely generated} if there is an epimorphism $P_{X_0}\to F$, and
\emph{finitely presented} if there is an exact sequence
$P_{X_1}\to P_{X_0}\to F\to 0$, and $\mod\CC$ denotes the category of
finitely presented right $\CC$-modules.  We use three standard
facts: direct summands of finitely presented modules are finitely presented;
the cokernel of a morphism between finitely presented modules is finitely
presented; and the kernel of an epimorphism from a finitely presented module
onto a finitely presented module is finitely generated.

For $F\in\Mod\CC$ define the \emph{conjugate} left $\CC$-module $F^*$ by
\[
F^*(X)=\Hom_{\Mod\CC}(F,P_X),
\]
and for $G\in\Mod\CC^{\op}$ define $G^*\in\Mod\CC$ by
$G^*(X)=\Hom_{\Mod\CC^{\op}}(G,P^X)$.  The Yoneda lemma gives
$(P_X)^*\cong P^X$ and $(P^X)^*\cong P_X$.  The \emph{evaluation}
$\delta_F\colon F\to F^{**}$ sends $x\in F(X)$ to the morphism $F^*\to P^X$
whose component at $Y$ sends $\varphi\in F^*(Y)=\Hom_{\Mod\CC}(F,P_Y)$ to
$\varphi_X(x)\in\CC(X,Y)$.  For
$F\in\Mod\CC$ and $G\in\Mod\CC^{\op}$, both $\Hom_{\Mod\CC}(F,G^*)$ and
$\Hom_{\Mod\CC^{\op}}(G,F^*)$ are identified with the families of bilinear
maps $F(X)\times G(Y)\to\CC(X,Y)$ natural in $X$ and $Y$.  The resulting
natural isomorphism
\begin{equation}\label{eq:conjugate-adjunction}
\Hom_{\Mod\CC}(F,G^*)\cong\Hom_{\Mod\CC^{\op}}(G,F^*)
\end{equation}
says that the conjugation functor
\[
(-)^*\colon\Mod\CC\to(\Mod\CC^{\op})^{\op}
\]
is left adjoint to the conjugation functor
$(-)^*\colon(\Mod\CC^{\op})^{\op}\to\Mod\CC$.  The unit at $F$ is
$\delta_F$, and the counit at $G$ is $\delta_G$, read in the opposite
category.  In particular the triangle identity
$(\delta_F)^*\circ\delta_{F^*}=1_{F^*}$ holds for every $F\in\Mod\CC$.

\begin{definition}\label{def:ref}
A right $\CC$-module $F$ is \emph{reflexive} if $\delta_F$ is an isomorphism.
The \emph{reflexive completion} of $\CC$ is the full subcategory
\[
\refl\CC=\{F\in\mod\CC\mid F^*\in\mod\CC^{\op},\ \delta_F
\text{ is an isomorphism}\}.
\]
For a ring $A$, let $M^*=\Hom_A(M,A)$. We write $\refl A$ for the
finitely presented right $A$-modules $M$ such that $M^*$ is finitely
presented as a left module and $M\to M^{**}$ is invertible.
\end{definition}

The following lemma collects the basic properties of $\refl\CC$ and
identifies $\refl(\proj A)$ with $\refl A$ for a ring $A$. Part~(4)
records the algebras for which every finite module is reflexive; it is
used in Example~\ref{ex:completion-vs-mod} and in
Appendix~\ref{sec:nilpotent}.

\begin{lemma}\label{lem:ref-basic}
Let $\CC$ be a category.
\begin{enumerate}
\item The category $\refl\CC$ is essentially small and idempotent complete, and
  $X\mapsto P_X$ is a fully faithful functor $\CC\to\refl\CC$. If $\CC$ is
  $R$-linear over a commutative coherent ring and $\CC(X,Y)$ is finitely
  presented over $R$ for all $X,Y\in\CC$, then $\Hom_{\Mod\CC}(F,G)$ is
  finitely presented over $R$ for all $F,G\in\refl\CC$. In particular,
  if $R=\kfield$ and $\CC$ is Hom-finite, then $\refl\CC$ is Hom-finite.
\item Conjugation restricts to a duality $(-)^*\colon\refl\CC\to\refl(\CC^{\op})$
  whose quasi-inverse is again conjugation.
\item Let $A$ be a ring. Evaluation at the object $A$
  of $\proj A$ induces an equivalence $\refl(\proj A)\simeq\refl A$.
\item For a finite-dimensional $\kfield$-algebra $A$, we have
  $\refl A=\mod A$ if and only if $A$ is self-injective.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} Finitely presented modules form a set up to isomorphism. They are closed
under finite direct sums and summands, as is the condition that evaluation
is invertible. The same applies to their conjugates. Thus $\refl\CC$ is
essentially small and idempotent complete. The Yoneda lemma gives
$(P_X)^*\cong P^X$ and $\delta_{P_X}$ invertible, so $P_X\in\refl\CC$. Over $R$, presentations
show that values of finitely presented functors are finitely presented
$R$-modules. A presentation of $F$ expresses $\Hom(F,G)$ as a kernel
between two such values of $G$; coherence of $R$ gives the assertion.

\noindent\textup{(2)} Let $F\in\refl\CC$.  Then $F^*\in\mod\CC^{\op}$ and
$F^{**}\cong F\in\mod\CC$.  Since $\delta_F$ is invertible, so is
$(\delta_F)^*$, and the identity $(\delta_F)^*\circ\delta_{F^*}=1_{F^*}$
shows that $\delta_{F^*}$ is invertible.  Thus $F^*\in\refl(\CC^{\op})$.  The
evaluations give natural isomorphisms from the identity functors to the
composites of the two conjugations.

\noindent\textup{(3)} Since $\End_A(A)\cong A$ by left multiplication, evaluation at $A$ is an
equivalence $\Mod(\proj A)\to\Mod A$ sending $P_X$ to $X$; under it,
finitely presented modules correspond to finitely presented $A$-modules.  The
same holds for left modules.  For $F\in\Mod(\proj A)$ we have
$F^*(A)=\Hom(F,P_A)\cong\Hom_A(F(A),A)$, and under these identifications
$\delta_F$ at $A$ is the evaluation map $F(A)\to F(A)^{**}$.  Hence
$F\in\refl(\proj A)$ if and only if $F(A)\in\refl A$.

\noindent\textup{(4)} Suppose that $A$ is self-injective. The modules $A_A$ and ${}_AA$ are injective, so $M\mapsto M^*$ is exact
on right and on left modules, and $M\mapsto M^{**}$ is exact.  Let
$P_1\to P_0\to M\to0$ be a projective presentation.  The evaluations of
$P_0$ and $P_1$ are isomorphisms, so the five lemma shows that $\delta_M$ is
an isomorphism.
Conversely, suppose that $\refl A=\mod A$, and let $I$ be an indecomposable
injective module. Choose a surjection $Q\to I^*$ from a finitely generated
projective left module $Q$. Applying $(-)^*$ gives an injection
$I\cong I^{**}\to Q^*$ into a projective module. This embedding splits,
so every indecomposable injective is projective. There are equally many isomorphism classes of indecomposable
injectives and projectives, namely as many as simple modules, so the
indecomposable injectives are all the indecomposable projectives; hence $A$
is self-injective.
\end{proof}

\subsection{Restriction and idempotence}
\label{subsec:restriction}

Let $\XX$ be an additive category and $\VV\subseteq\XX$ a subcategory. For
$Y\in\XX$ write
\[
\Phi_\VV(Y)=\XX(-,Y)|_\VV,\qquad
\Phi^\VV(Y)=\XX(Y,-)|_\VV.
\]
We call $\Phi_\VV\colon\XX\to\Mod\VV$ the \emph{restricted Yoneda functor}.
Section~\ref{subsec:reflexive-density} uses this notation for subcategories
of an arbitrary category. We identify $\CC$ with its Yoneda image in $\EE=\refl\CC$.
For $\CC\subseteq\UU\subseteq\EE$, the next theorem describes
$\refl\UU$ as a full subcategory of $\EE$.
Taking $\UU=\EE$ will prove idempotence.

\begin{theorem}\label{thm:restriction}
Let $\CC\subseteq\UU\subseteq\EE=\refl\CC$.
\begin{enumerate}
\item The functors $\Phi_\UU\colon\EE\to\Mod\UU$ and
  $\Phi^\UU\colon\EE^{\op}\to\Mod\UU^{\op}$ are fully faithful.  There are natural
  isomorphisms $\Phi_\UU(Y)^*\cong \Phi^\UU(Y)$ and $\Phi^\UU(Y)^*\cong \Phi_\UU(Y)$, and $\delta_{\Phi_\UU(Y)}$ is
  an isomorphism for every $Y\in\EE$.
\item For every $F\in\refl\UU$, the restriction $F|_\CC$ lies in $\EE$ and
  $F\cong \Phi_\UU(F|_\CC)$.
\item The functor $\Phi_\UU$ restricts to an equivalence from the full subcategory
  of those $Y\in\EE$ with $\Phi_\UU(Y)\in\mod\UU$ and $\Phi^\UU(Y)\in\mod\UU^{\op}$ onto
  $\refl\UU$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\iota^*\colon\Mod\UU\to\Mod\CC$ be restriction. Its right adjoint is
$(\iota_*G)(X)=\Hom_{\Mod\CC}(X,G)$, where $X\in\UU$ is viewed as a
$\CC$-module via $\UU\subseteq\refl\CC$. Yoneda gives
$\iota^*\iota_*G\cong G$. The adjunction isomorphism is
\begin{equation}\label{eq:restriction-adjunction}
\Hom_{\Mod\UU}(F,\iota_*G)\cong\Hom_{\Mod\CC}(\iota^*F,G).
\end{equation}
Similarly, since $\UU(X,c)\cong X^*(c)$ for $X\in\UU$ and $c\in\CC$,
restriction $\Mod\UU^{\op}\to\Mod\CC^{\op}$ has the right adjoint
$\iota'_*$ given by
\[
(\iota'_*G')(X)=\Hom_{\Mod\CC^{\op}}(X^*,G'),
\]
and its counit is invertible.

\noindent\textup{(1)} We have $\Phi_\UU(Y)=\iota_*Y$. The duality of
Lemma~\ref{lem:ref-basic}(2) gives
$\EE(Y,X)\cong\Hom_{\Mod\CC^{\op}}(X^*,Y^*)$, so
$\Phi^\UU(Y)=\iota'_*Y^*$. Since their counits are invertible, the
functors $\iota_*$ and $\iota'_*$ are fully faithful, and conjugation
$\EE^{\op}\to\refl(\CC^{\op})$ is an equivalence by
Lemma~\ref{lem:ref-basic}(2). Hence $\Phi_\UU$ and $\Phi^\UU$ are fully
faithful. Consequently, for $X\in\UU$,
\[
\Phi_\UU(Y)^*(X)=\Hom(\Phi_\UU(Y),\Phi_\UU(X))\cong\EE(Y,X)
=\Phi^\UU(Y)(X).
\]
The opposite calculation gives $\Phi^\UU(Y)^*\cong\Phi_\UU(Y)$.
At $X\in\UU$, evaluation sends $y\in\EE(X,Y)$ to the natural
transformation whose component at $Z\in\UU$ is
\[
\EE(Y,Z)\longrightarrow\EE(X,Z),\qquad a\longmapsto a\circ y.
\]
Under the isomorphism
$\Hom(\Phi^\UU(Y),\Phi^\UU(X))\cong\EE(X,Y)$ given by full faithfulness of
$\Phi^\UU$, this transformation corresponds to $y$. Hence $\delta_{\Phi_\UU(Y)}$ is invertible.

\noindent\textup{(2)} Put $G=F|_\CC$. Since $\UU(-,c)=\iota_*P_c$ for $c\in\CC$,
\eqref{eq:restriction-adjunction} identifies $F^*|_\CC$ with $G^*$.
Since $\UU(c,-)=\iota'_*P^c$ for $c\in\CC$, the adjunction for left modules
identifies $F^{**}|_\CC$ with $G^{**}$.
These identifications are restriction of natural transformations, so they
identify $\delta_F|_\CC$ with $\delta_G$. Hence $\delta_G$ is invertible.
Restricting presentations of $F$ and $F^*$ gives exact sequences
\[
U_1\longrightarrow U_0\longrightarrow G\longrightarrow0,
\qquad
W_1^*\longrightarrow W_0^*\longrightarrow G^*\longrightarrow0
\]
where $U_i,W_i\in\UU$ are regarded as right $\CC$-modules via
$\UU\subseteq\refl\CC$, and $W_i^*$ are their conjugates over $\CC$. Cokernels of maps between finitely
presented modules are finitely presented, so $G\in\refl\CC$.
Finally, naturally in $X\in\UU$,
\[
F(X)\cong\Hom(F^*,\Phi^\UU(X))
\cong\Hom_{\Mod\CC^{\op}}(G^*,X^*)
\cong\EE(X,G).
\]
Here the three isomorphisms use reflexivity of $F$, the adjunction for
left modules, and the conjugate duality of Lemma~\ref{lem:ref-basic}(2),
respectively. Thus $F\cong\Phi_\UU(G)$.

\noindent\textup{(3)} By (1), finite presentation of both functors gives
$\Phi_\UU(Y)\in\refl\UU$. By (2), every object of $\refl\UU$ arises in this way.
\end{proof}

We now apply Theorem~\ref{thm:restriction} with $\UU=\refl\CC$.
We first define reflexive equivalence and reflexive-rigidity for categories.

\begin{definition}\label{def:ref-rigid}
Two categories $\CC$ and $\CC'$ are \emph{reflexively equivalent} if
$\refl\CC\simeq\refl\CC'$. A category $\CC$ is \emph{reflexive-rigid} if its
Yoneda functor $\CC\to\refl\CC$ is an equivalence, that is, every object
of $\refl\CC$ is representable.
Two rings $A$ and $B$ are \emph{reflexively equivalent} if
$\refl A\simeq\refl B$, and a ring $A$ is \emph{reflexive-rigid} if
$\refl A=\proj A$.
\end{definition}

By Lemma~\ref{lem:ref-basic}(3), two rings $A$ and $B$ are reflexively
equivalent if and only if the categories $\proj A$ and $\proj B$ are, and
$A$ is reflexive-rigid if and only if $\proj A$ is.

\begin{theorem}\label{thm:idempotent}
For every category $\CC$, the Yoneda functor $\refl\CC\to\refl(\refl\CC)$ is
an equivalence.
\end{theorem}

\begin{proof}
Take $\UU=\EE=\refl\CC$ in Theorem~\ref{thm:restriction}.  Then $\Phi_\UU(Y)$ and
$\Phi^\UU(Y)$ are representable, hence finitely presented, and $\Phi_\UU$ is the Yoneda
functor.  Theorem~\ref{thm:restriction}(3) shows that it is an equivalence
onto $\refl\EE$.
\end{proof}

\begin{corollary}\label{cor:category-correspondence}
A category is equivalent to the reflexive completion of some category if
and only if it is reflexive-rigid. Reflexive completion induces a bijection
\[
\frac{\{\text{$R$-linear additive categories}\}}{\text{reflexive equivalence}}
\ \longleftrightarrow\
\frac{\{\text{reflexive-rigid $R$-linear additive categories}\}}{\text{$R$-linear equivalence}}.
\]
The forward map is $[\CC]\mapsto[\refl\CC]$, and its inverse sends
a reflexive-rigid category to its reflexive equivalence class.
For $R=\kfield$, the bijection restricts to Hom-finite categories.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:idempotent} shows that $\refl\CC$ is reflexive-rigid and
reflexively equivalent to $\CC$. Conversely, a reflexive-rigid category
$\EE$ is equivalent to $\refl\EE$. If $\EE$ and $\EE'$ are reflexive-rigid,
then $\refl\EE\simeq\refl\EE'$ if and only if $\EE\simeq\EE'$.
This proves that the two maps are mutually inverse.
The last assertion follows from Lemma~\ref{lem:ref-basic}(1).
\end{proof}

\begin{remark}\label{rem:isbell}
The first assertion of Corollary~\ref{cor:category-correspondence} has the
following analogue for Isbell's reflexive completion \cite{Isb,AL}, which
is built from all presheaves: a category is equivalent to such a
completion exactly when every functor on it that is reflexive in Isbell's
sense is representable \cite[Corollary~9.5]{AL}.
Avery and Leinster call these categories \emph{reflexively complete}.
In our additive setting, we require finite presentation of both $F$ and
$F^*$. Finite presentation of $F$ makes $\refl\CC$ essentially small
(Lemma~\ref{lem:ref-basic}(1)), and finite presentation of $F^*$ makes
conjugation a duality between $\refl\CC$ and $\refl(\CC^{\op})$
(Lemma~\ref{lem:ref-basic}(2)).
\end{remark}

An \emph{additive generator} of $\EE$ is an object $G$ with
$\EE=\add G$. Its existence decides whether $\EE$ is equivalent to
$\proj\Gamma$ for an $R$-algebra $\Gamma$.

\begin{proposition}\label{prop:generator}
Let $\EE=\refl\CC$.
\begin{enumerate}
\item The category $\EE$ has an additive generator if and only if
 $\EE\simeq\proj\Gamma$ for a reflexive-rigid $R$-algebra $\Gamma$.
 In this case $\Gamma$ is unique up to $R$-linear Morita equivalence,
 and one can take $\Gamma=\End_\EE(G)$ for any additive generator $G$.
\item Suppose $R=\kfield$ and $\CC$ is Hom-finite.
 The conditions in \textup{(1)} hold if and only if $\ind\EE$ is finite.
 Every algebra $\Gamma$ with $\EE\simeq\proj\Gamma$ is then
 finite-dimensional over $\kfield$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} If $\EE=\add G$, the functor $\Hom_\EE(G,-)$ gives an
equivalence $\EE\simeq\proj\Gamma$ for $\Gamma=\End_\EE(G)$.
Under this equivalence and Lemma~\ref{lem:ref-basic}(3), the Yoneda
functor $\EE\to\refl\EE$ corresponds to the inclusion
$\proj\Gamma\subseteq\refl\Gamma$. Theorem~\ref{thm:idempotent}
therefore gives $\refl\Gamma=\proj\Gamma$.
Conversely, $\proj\Gamma=\add\Gamma$ has an additive generator.
Two such algebras have equivalent projective categories, hence are
Morita equivalent.

\noindent\textup{(2)} By Lemma~\ref{lem:ref-basic}(1), $\EE$ is
Hom-finite and idempotent complete, hence Krull--Schmidt.
It has an additive generator precisely when it has finitely many
indecomposable isomorphism classes. For any equivalence
$\proj\Gamma\simeq\EE$, the image $G$ of $\Gamma_\Gamma$ satisfies
$\Gamma\cong\End_\EE(G)$, which is finite-dimensional.
\end{proof}

\begin{example}\label{ex:completion-vs-mod}
Let $\Delta=\kfield[x]/(x^2)$, $S=\Delta/(x)$ and $\EE=\mod\Delta$.
Every finite $\Delta$-module is a direct sum of copies of $\Delta$ and $S$.
Thus $\EE=\add(\Delta\oplus S)$, and evaluation at $\Delta\oplus S$ gives
\[
\mod\EE\simeq\mod\End_\Delta(\Delta\oplus S).
\]
The endomorphism algebra has two simple modules, one for each indecomposable
summand, whereas the abelian category $\EE$ has only one simple object.
Hence $\mod\EE$ is not equivalent to $\EE$. Thus applying
$\CC\mapsto\mod\CC$ to $\CC=\proj\Delta$ twice changes the category, since
$\mod(\proj\Delta)\simeq\EE$. Since $\Delta$ is self-injective,
Lemma~\ref{lem:ref-basic}(4) gives $\refl\Delta=\EE$, so
$\refl(\proj\Delta)\simeq\EE$ by Lemma~\ref{lem:ref-basic}(3), and
Theorem~\ref{thm:idempotent} gives
$\refl\EE\simeq\refl(\refl(\proj\Delta))\simeq\refl(\proj\Delta)\simeq\EE$.
\end{example}

\begin{example}\label{ex:infinite-relations}
Even for a Hom-finite category $\CC$, a module $F$ with $F$ and $F^*$
finitely generated need not be finitely presented. Thus using finite
generation in Definition~\ref{def:ref} would give a different category. Let $\CC$ be the additive hull of the $\kfield$-linear category
\[
 c_i\longrightarrow a\longrightarrow b\longrightarrow d\qquad(i\ge1),
\]
with all paths of length two zero. Each vertex has endomorphism ring
$\kfield$, so this hull is Krull--Schmidt. Let $F$ take the value $\kfield$ at $a$ and zero at every other vertex. Then
\[
0\longrightarrow\bigoplus_{i\ge1}P_{c_i}\longrightarrow P_a
\longrightarrow F\longrightarrow0.
\]
Thus $F$ is finitely generated but not finitely presented. A morphism
$F\to P_X$ is an element of $\CC(a,X)$ annihilated by composition with
every arrow $c_i\to a$, and up to scalars the only nonzero such element is
the arrow $a\to b$. Hence $F^*$ is the left simple functor at $b$ and has the presentation
$0\to P^d\to P^b\to F^*\to0$. Its conjugate is $F$, and the evaluation of
$F$ is invertible. Both $F$ and $F^*$ are therefore finitely generated, but
$F\notin\refl\CC$.
\end{example}

\subsection{Reflexively dense subcategories}
\label{subsec:reflexive-density}

For a fixed category $\EE$, we consider subcategories $\CC$ for which
the restricted Yoneda functor $\Phi_\CC$ induces an equivalence
$\EE\to\refl\CC$. For $\EE=\refl A$, these include the essential images of
$\proj B$ under equivalences $\refl B\simeq\refl A$, for the rings $B$
reflexively equivalent to $A$. Section~\ref{subsec:algebra-order} uses these
images to compare such rings $B$.

\begin{definition}\label{def:reflexive-density}
Let $\EE$ be a category. A subcategory $\CC\subseteq\EE$ is
\emph{reflexively dense} in $\EE$ if the restricted Yoneda functor
induces an equivalence
$\Phi_\CC\colon\EE\xrightarrow{\sim}\refl\CC$. These subcategories
form a poset $\rd(\EE)$ under inclusion.
\end{definition}

The following lemma records the basic properties of reflexively dense
subcategories.

\begin{lemma}\label{lem:density-basic}
Let $\EE$ be a category.
\begin{enumerate}
\item For every category $\CC$, both the Yoneda image of $\CC$ and
  $\refl\CC$ are reflexively dense subcategories of $\refl\CC$.  In particular $\refl\CC$ is
  the greatest element of $\rd(\refl\CC)$.
\item If $\CC\in\rd(\EE)$, then $\Phi^\CC$ is an equivalence
  $\EE^{\op}\to\refl(\CC^{\op})$.  In particular $\CC^{\op}\in\rd(\EE^{\op})$.
\item An equivalence $\Psi\colon\EE\to\EE'$ induces an isomorphism of posets
  $\rd(\EE)\to\rd(\EE')$ sending $\CC$ to the subcategory of objects
  isomorphic to objects of $\Psi(\CC)$.
\item Two categories are reflexively equivalent if and only if they are
  equivalent to two reflexively dense subcategories of one category.
\item For every ring $A$, $\proj A\in\rd(\refl A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} By the Yoneda lemma, the functor
$\Phi_\CC\colon\refl\CC\to\Mod\CC$ is isomorphic to the inclusion of
$\refl\CC$ into $\Mod\CC$. For $\refl\CC$ itself use
Theorem~\ref{thm:idempotent}.

\noindent\textup{(2)} Under $\EE\simeq\refl\CC$, Theorem~\ref{thm:restriction}(1) identifies
$\Phi^\CC$ with $\Phi_\CC$ followed by conjugation.

\noindent\textup{(3)} Transport of functors along an equivalence preserves conjugation,
finite presentation, and evaluation, and hence reflexive density.

\noindent\textup{(4)} Transport the Yoneda image of $\CC'$ into $\refl\CC$ using the given
equivalence. Conversely, two reflexively dense subcategories have equivalent completions
by definition.

\noindent\textup{(5)} Apply (1) to $\proj A$ and use Lemma~\ref{lem:ref-basic}(3).
\end{proof}

Theorem~\ref{thm:restriction}(3) gives the following criterion for
$\UU\in\rd(\EE)$ when $\UU$ contains a reflexively dense subcategory.

\begin{proposition}\label{prop:above}
Let $\CC\in\rd(\EE)$ and let $\UU$ be a subcategory with
$\CC\subseteq\UU\subseteq\EE$.  Then $\UU\in\rd(\EE)$ if and only if
$\Phi_\UU(Y)\in\mod\UU$ and $\Phi^\UU(Y)\in\mod\UU^{\op}$ for every
$Y\in\EE$.
\end{proposition}

\begin{proof}
The equivalence $\Phi_\CC\colon\EE\to\refl\CC$ identifies $\UU$ with a
subcategory of $\refl\CC$ containing the image of the Yoneda functor, and
$\Phi_\UU$ with the functor $\Phi_{\UU'}$ of Theorem~\ref{thm:restriction}, where
$\UU'$ is the image of $\UU$.  Apply Theorem~\ref{thm:restriction}(3) to
$\UU'$.
\end{proof}

We next show that $\add(\CC_1\cup\cdots\cup\CC_m)$ is reflexively
dense whenever each $\CC_i$ is reflexively dense. Under additional
finiteness hypotheses, adjoining finitely many arbitrary objects also
preserves reflexive density; this gives Corollary~\ref{cor:enlargement}.

\begin{proposition}\label{prop:adjoin}
Let $\CC_1,\ldots,\CC_m\in\rd(\EE)$, where $m\ge1$.
\begin{enumerate}
\item The subcategory $\add(\CC_1\cup\cdots\cup\CC_m)$ is reflexively dense.
\item Suppose $\EE$ is linear over a commutative coherent ring $R$ and
 $\EE(X,Y)$ is finitely presented over $R$ for all $X,Y\in\EE$. For any
 $X_1,\ldots,X_r\in\EE$, the subcategory
 $\add(\CC_1\cup\cdots\cup\CC_m\cup\{X_1,\ldots,X_r\})$ is reflexively dense.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} Put $\UU=\add(\bigcup_i\CC_i)$. A right $\UU$-module is finitely
 generated whenever its restrictions to all $\CC_i$ are: take the sum of
 their finite sets of generators. For $H=\Phi_\UU(Y)$ each restriction is
 finitely presented, so choose an epimorphism $\UU(-,W)\to H$. Its kernel
 restricts to a finitely generated module on every $\CC_i$, since both terms
 restrict to finitely presented modules. Hence the kernel is finitely
 generated and $H$ is finitely presented. The argument for left modules is the same. Apply Proposition~\ref{prop:above}.

\noindent\textup{(2)} Put
 $\UU'=\add(\CC_1\cup\cdots\cup\CC_m\cup\{X_1,\ldots,X_r\})$. A right
 $\UU'$-module $H'$ is finitely generated whenever its restrictions to all
 $\CC_i$ are finitely generated and every $H'(X_j)$ is a finitely generated
 $R$-module: finitely many $R$-generators of $H'(X_j)$ define a morphism
 from a finite direct sum of copies of $\UU'(-,X_j)$ to $H'$ which is
 surjective at $X_j$. For $H=\Phi_{\UU'}(Y)$ the $R$-modules
 $H(X_j)=\EE(X_j,Y)$ are finitely presented, so we can choose an
 epimorphism $\UU'(-,W)\to H$. Let $K$ be its kernel. As in (1), each
 restriction $K|_{\CC_i}$ is finitely generated. Each $K(X_j)$ is the
 kernel of an $R$-linear map $\EE(X_j,W)\to\EE(X_j,Y)$ between finitely
 presented $R$-modules, hence is finitely generated because $R$ is
 coherent. Thus $K$ is finitely generated and $H$ is finitely presented.
 Apply the same argument to left modules and use
 Proposition~\ref{prop:above}.
\end{proof}

For finite-dimensional $\kfield$-algebras, the next corollary can also be
derived from results of Ma and Sauter
\cite[Lemmas~2.1, 2.2, 2.9 and~3.3]{MS}.

\begin{corollary}\label{cor:enlargement}
Let $R$ be commutative coherent and $A$ an $R$-algebra finitely presented as
an $R$-module. For $X\in\refl A$, the functor $\Hom_A(A\oplus X,-)$ induces
an equivalence
\[
\refl A\simeq\refl\End_A(A\oplus X).
\]
In particular this holds for finite-dimensional $\kfield$-algebras and for
module-finite algebras over commutative Noetherian rings.
\end{corollary}

\begin{proof}
Finite presentations over $A$ give finite presentations over $R$.
For finitely presented $A$-modules $M,N$, an $A$-presentation of $M$ expresses
$\Hom_A(M,N)$ as a kernel between finite sums of $N$; hence it is finitely
presented over $R$. Since $\proj A\in\rd(\refl A)$ by Lemma~\ref{lem:density-basic}(5),
Proposition~\ref{prop:adjoin}(2) gives $\add(A\oplus X)\in\rd(\refl A)$.
Finally, evaluation at $A\oplus X$ gives
$\add(A\oplus X)\simeq\proj\End_A(A\oplus X)$, and
Lemma~\ref{lem:ref-basic}(3) identifies $\refl(\proj\End_A(A\oplus X))$ with
$\refl\End_A(A\oplus X)$.
\end{proof}

When $\EE$ has weak kernels and weak cokernels, reflexive density
can be tested by approximations. Recall that a \emph{weak kernel} of a morphism $f\colon X\to Y$ in $\EE$ is
a morphism $K\to X$ for which
$\EE(-,K)\to\EE(-,X)\to\EE(-,Y)$ is exact; weak cokernels are defined
dually. As for rings, a category $\CC$ is \emph{two-sided coherent} if it has
weak kernels and weak cokernels; for $\CC=\proj A$ this means that
the ring $A$ is left and right coherent.
A subcategory is \emph{functorially finite} if every object has a right
approximation by it and a left approximation by it. A right approximation
$U\to Y$ means that all maps from objects of the subcategory to $Y$ factor
through it; the left condition is dual.

\begin{proposition}\label{prop:coherent-approximation}
Let $\CC\in\rd(\EE)$ and $\CC\subseteq\UU\subseteq\EE$. If $\EE$ is
two-sided coherent, the following are equivalent.
\begin{enumerate}
\item $\UU\in\rd(\EE)$.
\item $\UU$ is functorially finite in $\EE$.
\item $\UU$ is two-sided coherent.
\end{enumerate}
\end{proposition}

\begin{proof}
\noindent$\textup{(1)}\ \Rightarrow\ \textup{(2)}$: Finite generators of $\Phi_\UU(Y)$ and $\Phi^\UU(Y)$
give the two approximations.

\noindent$\textup{(2)}\ \Rightarrow\ \textup{(1)}$: Choose a right approximation $U_0\to Y$, a weak
kernel $W\to U_0$ in $\EE$, and a right approximation $U_1\to W$.
Then $\UU(-,U_1)\to\UU(-,U_0)\to\Phi_\UU(Y)\to0$ is a presentation.
The opposite argument gives a presentation of $\Phi^\UU(Y)$. Apply
Proposition~\ref{prop:above}.

\noindent$\textup{(2)}\ \Rightarrow\ \textup{(3)}$: Approximate in $\UU$ a weak kernel or weak cokernel
computed in $\EE$.

\noindent$\textup{(3)}\ \Rightarrow\ \textup{(1)}$: Identify $\EE$ with $\refl\CC$. Write $Y\in\EE$ as the kernel of a map
between representable $\CC$-modules by applying $(-)^*$ to a presentation of $Y^*$.
It is also a kernel in $\EE$, and the two representing objects belong to
$\UU$. Thus $\Phi_\UU(Y)$ is a kernel between representable $\UU$-modules.
Two successive weak kernels in $\UU$ give a finite presentation of a
kernel between representables, so $\Phi_\UU(Y)$ is finitely presented.
Use weak cokernels for $\Phi^\UU(Y)$ and apply Proposition~\ref{prop:above}.
\end{proof}

We next give sufficient conditions for a subcategory $\CC\subseteq\VV$
to be reflexively dense in $\VV$. Part~(2) will be applied with $\VV$
abelian in
Proposition~\ref{thm:module-category} and Theorem~\ref{thm:nilpotent}.

\begin{proposition}\label{prop:density}
Let $\VV$ be a category and $\CC\subseteq\VV$ a subcategory.
Suppose that the functors $\Phi_\CC\colon\VV\to\Mod\CC$ and
$\Phi^\CC\colon\VV^{\op}\to\Mod\CC^{\op}$ are fully faithful and
take values in $\mod\CC$ and $\mod\CC^{\op}$, respectively.
\begin{enumerate}
\item The functor $\Phi_\CC$ takes values in $\refl\CC$.
\item If moreover every morphism of $\CC$ has a kernel in $\VV$, then
  $\Phi_\CC\colon\VV\to\refl\CC$ is an equivalence, that is,
  $\CC\in\rd(\VV)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} Full faithfulness identifies
$\Phi_\CC(Y)^*\cong\Phi^\CC(Y)$ and
$\Phi^\CC(Y)^*\cong\Phi_\CC(Y)$ by composition. Under these
identifications evaluation sends $y\colon X\to Y$ to
$(a\colon Y\to Z)\mapsto a\circ y$, as in the proof of
Theorem~\ref{thm:restriction}(1), and hence is invertible. The assumed finite
presentations therefore give $\Phi_\CC(Y)\in\refl\CC$.

\noindent\textup{(2)} For $F\in\refl\CC$, apply $(-)^*$ to a presentation
$P^{W_1}\to P^{W_0}\to F^*\to0$. If $g\colon W_0\to W_1$ is the
corresponding morphism, this gives
$0\to F\to P_{W_0}\xrightarrow{P_g}P_{W_1}$.
For its kernel $Z$ in $\VV$ we have $F\cong\Phi_\CC(Z)$.
Thus $\Phi_\CC$ is essentially surjective as well as fully faithful.
\end{proof}

\subsection{An order on Morita equivalence classes}
\label{subsec:algebra-order}

We define a relation on Morita equivalence classes by requiring an equivalence
$F\colon\refl A\to\refl B$ to satisfy $F(\proj A)\subseteq\proj B$.
Proposition~\ref{prop:adjoin}(1) will give a common upper bound for any
two reflexively equivalent rings. For module-finite algebras over a
Noetherian ring, Proposition~\ref{prop:order-descriptions}(2) shows that
$[A]\leref[B]$ holds if and only if $B$ is Morita equivalent to
$\End_A(A\oplus X)$ for some $X\in\refl A$, as in the introduction.

\begin{definition}\label{def:reflexive-order}
For $R$-algebras $A$ and $B$, write $[A]\leref[B]$ if there is an
$R$-linear equivalence $F\colon\refl A\to\refl B$ such that
$F(P)\in\proj B$ for every $P\in\proj A$. Here $[A]$ denotes
the $R$-linear Morita equivalence class of $A$.
\end{definition}

Recall that a ring $A$ is semiperfect precisely when $\proj A$ is
Krull--Schmidt. In this case $\proj A$ has finitely many indecomposable
objects up to isomorphism. We use this finiteness to prove that
$\leref$ is antisymmetric for semiperfect rings.

\begin{proposition}\label{prop:reflexive-order}
Let $A$ and $B$ be $R$-algebras.
\begin{enumerate}
\item The relation $\leref$ is a preorder on $R$-linear Morita equivalence classes.
\item The categories $\refl A$ and $\refl B$ are $R$-linearly equivalent
 if and only if there is an $R$-algebra $C$ such that
 $[A]\leref[C]$ and $[B]\leref[C]$.
 Given $F\colon\refl A\xrightarrow{\sim}\refl B$, one can take
 \[
 C=\End_B(B\oplus F(A)).
 \]
 If $A$ and $B$ are semiperfect, then this $C$ is semiperfect.
\item The relation $\leref$ restricts to a partial order on Morita equivalence
 classes of semiperfect $R$-algebras.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} Morita equivalences induce equivalences of reflexive
categories carrying projectives onto projectives. Thus the relation is
well defined on Morita equivalence classes. Identity functors and composition give
reflexivity and transitivity.

\noindent\textup{(2)} Suppose $F\colon\refl A\to\refl B$ is an
equivalence. By Lemma~\ref{lem:density-basic}(3),(5), both
$\proj B$ and $F(\proj A)$ are reflexively dense in $\refl B$.
Proposition~\ref{prop:adjoin}(1) shows that
$\UU=\add(B\oplus F(A))$ is reflexively dense. Evaluation at
$B\oplus F(A)$ identifies $\refl\UU$ with $\refl C$, and the restricted
Yoneda functor $\Phi_\UU$ sends both subcategories into $\proj C$. Hence
$[A]\leref[C]$ and $[B]\leref[C]$.
If $A$ and $B$ are semiperfect, then $A$ and $B$ are finite direct
sums of objects with local endomorphism rings. Full faithfulness of
$F$ gives such a decomposition of $F(A)$, hence of $B\oplus F(A)$.
Its endomorphism ring $C$ is therefore semiperfect.
Conversely, a common upper bound gives
$\refl A\simeq\refl C\simeq\refl B$.

\noindent\textup{(3)} For semiperfect $A$ and $B$, let
$F\colon\refl A\to\refl B$ be an equivalence with
$F(\proj A)\subseteq\proj B$. Then $F$ induces an injection
$\ind(\proj A)\to\ind(\proj B)$ between finite sets.
If $[B]\leref[A]$ also holds, the two sets have the same cardinality.
Thus $F(\proj A)=\proj B$ up to isomorphism, and
$A$ and $B$ are Morita equivalent.
\end{proof}

The next proposition characterizes $[A]\leref[B]$ using idempotents
and endomorphism rings.

\begin{proposition}\label{prop:order-descriptions}
The relation in Definition~\ref{def:reflexive-order} has the following
descriptions.
\begin{enumerate}
\item For semiperfect $R$-algebras $A$ and $B$, the condition
 $[A]\leref[B]$ is equivalent to the existence of an idempotent $e\in B$
 such that $A$ is $R$-linearly Morita equivalent to $eBe$ and
 $(-)e$ restricts to an equivalence $\refl B\to\refl(eBe)$.
\item Suppose that $R$ is Noetherian. For module-finite $R$-algebras $A$
 and $B$, the condition $[A]\leref[B]$ is equivalent to $B$ being
 $R$-linearly Morita equivalent to $\End_A(A\oplus X)$ for some
 $X\in\refl A$. The $R$-algebra $C$ in
 Proposition~\ref{prop:reflexive-order}(2) is then module-finite; in
 particular it is finite-dimensional if $R=\kfield$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} Suppose $F\colon\refl A\to\refl B$ witnesses
$[A]\leref[B]$. The subcategory $F(\proj A)$ is generated by finitely
many indecomposable projectives. Since $B$ is semiperfect, their sum is
isomorphic to $eB$ for some idempotent $e\in B$. Hence
$F(\proj A)=\add(eB)$ up to isomorphism, and $A$ is Morita equivalent
to $eBe$. This subcategory is reflexively dense by
Lemma~\ref{lem:density-basic}(3),(5). Evaluating the restricted Yoneda functor at
$eB$ gives $\Hom_B(eB,-)=(-)e$, and $\add(eB)\simeq\proj(eBe)$, so
Lemma~\ref{lem:ref-basic}(3) shows that this functor induces the required
equivalence. Conversely, a quasi-inverse of $(-)e$ sends
$\proj(eBe)$ to $\add(eB)\subseteq\proj B$. Composing with the
Morita equivalence for $A$ proves $[A]\leref[B]$.

\noindent\textup{(2)} For an equivalence $F$ witnessing $[A]\leref[B]$,
put $M=F^{-1}(B)\in\refl A$. Since $F(A)\in\add B$, we have $A\in\add M$.
Choose $n$ with $M^{\oplus n}\cong A\oplus X$; then $X\in\refl A$.
Since $F$ is fully faithful and $R$-linear, $\End_A(M)\cong\End_B(B)\cong B$
as $R$-algebras. Hence
$\End_A(A\oplus X)\cong M_n(B)$, which is Morita equivalent to $B$.
Conversely, Corollary~\ref{cor:enlargement} gives an equivalence
$\Hom_A(A\oplus X,-)\colon\refl A\to\refl\End_A(A\oplus X)$ sending
$\proj A$ into projectives.
Finally, $B\oplus F(A)$ is a finite $B$-module, so its endomorphism
algebra $C$ is module-finite over $R$.
\end{proof}

We can now define minimality using this partial order.

\begin{definition}\label{def:reflexive-minimal}
A semiperfect $R$-algebra $A$ is \emph{reflexive-minimal} if $[A]$ is
a minimal element under $\leref$ among semiperfect $R$-algebras.
Equivalently, every
idempotent $e\in A$ for which $(-)e$ restricts to an equivalence
$\refl A\to\refl(eAe)$ is full, that is, $AeA=A$.
\end{definition}

The equivalent form follows from Proposition~\ref{prop:order-descriptions}(1),
since for an idempotent $e$ of a semiperfect algebra $A$, the corner $eAe$
is Morita equivalent to $A$ if and only if $eA$ has every indecomposable
projective $A$-module as a direct summand, that is, if and only if $e$ is
full. Since $[B]\leref[A]$ implies $\refl B\simeq\refl A$, a semiperfect
$R$-algebra $A$ is reflexive-minimal exactly when $[A]$ is minimal among the
Morita equivalence classes of semiperfect $R$-algebras reflexively equivalent to $A$.
Extending the last assertion of Proposition~\ref{prop:order-descriptions}(2),
if $R$ is Noetherian and $A$
is module-finite, then every $R$-algebra $B$ with an $R$-linear equivalence $F\colon\refl B\to\refl A$ is
module-finite, since $B\cong\End_A(F(B))$ and $F(B)$ is a finite
$A$-module. Thus the reflexive equivalence class of a module-finite algebra
consists of module-finite algebras, and that of a finite-dimensional
$\kfield$-algebra consists of finite-dimensional algebras.

To compare the algebras in a reflexive equivalence class inside one
category, note that an equivalence $F\colon\refl B\to\EE$ sends $\proj B$ to
the reflexively dense subcategory $\add F(B)$. If
$G\colon\refl B\to\EE$ is another equivalence, the autoequivalence
$GF^{-1}$ of $\EE$ sends $\add F(B)$ to $\add G(B)$.

\begin{proposition}\label{prop:order-orbits}
Let $A$ be a finite-dimensional $\kfield$-algebra and $\EE=\refl A$.
There is a bijection
\[
\frac{\{\CC\in\rd(\EE)\mid\CC\text{ has an additive generator}\}}
 {\text{autoequivalences of }\EE}
\ \longleftrightarrow\
\frac{\{B\mid B\text{ is finite-dimensional},\ \refl B\simeq\EE\}}
 {\text{Morita equivalence}},
\]
sending $\add M$ to $[\End_\EE(M)]$.
For $\CC=\add M$ and $\mathcal D=\add N$ in $\rd(\EE)$,
\[
[\End_\EE(M)]\leref[\End_\EE(N)]
\quad\Longleftrightarrow\quad
\Psi(\CC)\subseteq\mathcal D
\text{ for some autoequivalence }\Psi\text{ of }\EE.
\]
\end{proposition}

\begin{proof}
For $\CC=\add M\in\rd(\EE)$, evaluation at $M$ identifies
$\refl\CC$ with $\refl\End_\EE(M)$, and $\End_\EE(M)$ is
finite-dimensional. Every algebra $B$ with $\refl B\simeq\EE$
arises by transporting $\proj B$ into $\EE$.
Two such subcategories give Morita equivalent algebras precisely when
they are equivalent. An equivalence $\CC\to\mathcal D$ induces
$\refl\CC\simeq\refl\mathcal D$; composing with the equivalences
$\Phi_\CC$ and $\Phi_{\mathcal D}$ gives an autoequivalence of $\EE$ carrying
$\CC$ onto $\mathcal D$. This proves the bijection.
Under the same identifications, an equivalence preserving projectives
in the sense of Definition~\ref{def:reflexive-order} corresponds
exactly to an autoequivalence $\Psi$ with $\Psi(\CC)\subseteq\mathcal D$.
\end{proof}

\section{Reflexive-minimal algebras and equivalence criteria}
\label{sec:minimal}

We prove Theorem~\ref{thmi:minimal}. By
Proposition~\ref{prop:order-orbits}, the order $\leref$ on Morita equivalence classes
in the reflexive equivalence class of $A$ corresponds to inclusion of
reflexively dense subcategories of $\refl A$, up to autoequivalences of
$\refl A$. So we look for a least reflexively dense subcategory.
Section~\ref{subsec:simple-support} identifies indecomposable objects that
every reflexively dense subcategory of a Krull--Schmidt category must
contain. Sections~\ref{subsec:centralizers} and~\ref{subsec:corners}
determine, for an idempotent $e$ of a module-finite algebra $A$ over a
commutative Noetherian ring, when $\add(eA)$ is reflexively dense in
$\refl A$. Section~\ref{subsec:least} proves that $\add(\emin A)$ is the
least reflexively dense subcategory and recovers all algebras in the
reflexive equivalence class of $A$ from $\Amin$. Its arguments are written
for module-finite algebras over a henselian local ring, so that they also
apply in the proof of Theorem~\ref{thm:local-minimum}.
Section~\ref{subsec:examples-minimal} computes examples over a field.

\subsection{Objects contained in every reflexively dense subcategory}
\label{subsec:simple-support}

Let $\EE$ be a Krull--Schmidt category. For an indecomposable object $U$ the algebra
$\End_\EE(U)$ is local, and a morphism $X\to U$ lies in $\rad_\EE(X,U)$ if and
only if it is not a split epimorphism; dually, a morphism $U\to X$ lies in
$\rad_\EE(U,X)$ if and only if it is not a split monomorphism.  The
\emph{simple functors} at $U$ are
\[
S_U=\EE(-,U)/\rad_\EE(-,U)\in\Mod\EE,\qquad
S^U=\EE(U,-)/\rad_\EE(U,-)\in\Mod\EE^{\op}.
\]
For $X\in\EE$ we have $S_U(X)\ne0$ if and only if $U$ is isomorphic to a
direct summand of $X$.

\begin{definition}\label{def:simple-support}
For a Krull--Schmidt category $\EE$, let $\Sigma(\EE)\subseteq\ind\EE$
consist of the indecomposable objects $U$ for which there are $Y\in\EE$
and $j\in\{0,1\}$ such that
\[
\Ext^j_{\Mod\EE}(S_U,P_Y)\ne0\qquad\text{or}\qquad
\Ext^j_{\Mod\EE^{\op}}(S^U,P^Y)\ne0.
\]
Here $\Ext^0$ means $\Hom$, and the extension groups are taken in the abelian
categories $\Mod\EE$ and $\Mod\EE^{\op}$.
\end{definition}

We show that every reflexively dense subcategory of $\EE$ contains
the objects in $\Sigma(\EE)$. For $\EE=\refl A$,
Theorem~\ref{thm:least}(2) will identify these objects with the projectives
$e_iA$ indexed by $\Iref(A)$ (Construction~\ref{con:minimal-algebra}) when
$(-)\emin$ restricts to an equivalence $\refl A\to\refl(\emin A\emin)$, for
example when $A$ is Artinian.

\begin{lemma}\label{lem:simple-support}
Let $\EE$ be a Krull--Schmidt category.
\begin{enumerate}
\item Every equivalence $F\colon\EE\to\EE'$ induces a bijection
 $\Sigma(\EE)\to\Sigma(\EE')$.
\item If $\CC\in\rd(\EE)$, then $\Sigma(\EE)\subseteq\ind\CC$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} An equivalence transports representable and simple functors, and
preserves their $\Hom$ and $\Ext^1$ groups.

\noindent\textup{(2)} Let $\iota^*\colon\Mod\EE\to\Mod\CC$ be restriction. Its right
adjoint satisfies
\[
(\iota_*G)(X)=\Hom_{\Mod\CC}(\Phi_\CC(X),G),\qquad
\iota_*\Phi_\CC(Y)\cong P_Y.
\]
If $\iota^*T=0$, adjunction gives $\Hom(T,P_Y)=0$. Every extension
$0\to P_Y\xrightarrow{a}W\to T\to0$ splits: restriction makes
$\iota^*a$ invertible, and adjunction sends its inverse to a retraction of
$a$. Hence $\Ext^1(T,P_Y)=0$ as well.
If $U\notin\CC$, no object of $\CC$ has $U$ as a summand, so
$\iota^*S_U=0$, and hence
\[
\Hom_{\Mod\EE}(S_U,P_Y)=\Ext^1_{\Mod\EE}(S_U,P_Y)=0.
\]
Applying the same argument to $\CC^{\op}\in\rd(\EE^{\op})$ gives
\[
\Hom_{\Mod\EE^{\op}}(S^U,P^Y)=\Ext^1_{\Mod\EE^{\op}}(S^U,P^Y)=0.
\]
Thus $U\notin\Sigma(\EE)$.
\end{proof}

\subsection{Double centralizers}
\label{subsec:centralizers}

To determine which projectives generate a reflexively dense subcategory,
we study restriction to a corner. Throughout
Sections~\ref{subsec:centralizers} and~\ref{subsec:corners}, let $R$ be a
commutative Noetherian ring,
$A$ a module-finite $R$-algebra,
and $e\in A$ an idempotent. The module $Ae$ is a right $eAe$-module
and $eA$ is a left $eAe$-module, and we consider the maps
\[
\lambda\colon A\to\End_{eAe}(Ae),\ \lambda(a)(p)=ap,\qquad
\rho\colon A^{\op}\to\End_{(eAe)^{\op}}(eA),\ \rho(a)(q)=qa.
\]
A module $M$ over a ring $\Lambda$ has the \emph{double centralizer
property} if the map $\Lambda\to\End_{\End_\Lambda(M)}(M)$ given by the action
is bijective. Thus $\lambda$ is bijective exactly when the left $A$-module
$Ae$ has the double centralizer property, and $\rho$ is bijective exactly when the right
$A$-module $eA$ has it. In Section~\ref{subsec:corners} we show that
$(-)e$ restricts to an equivalence $\refl A\to\refl(eAe)$ exactly when
$\lambda$ and $\rho$ are bijective. For Artinian rings, the criterion using simple modules in the
next lemma is due to Fuller \cite[Theorem~4]{Ful}; Cunningham, Rutter and
Turnidge \cite[Theorem~2.6]{CRT} give a version for right perfect rings.
The proof below uses an adjunction to obtain the form over $R$ for all
finite modules.

\begin{lemma}\label{lem:centralizer}
The map $\lambda$ is bijective if and only if
\begin{equation}\label{eq:ring-corner-test}
\Hom_A(Y,A)=\Ext^1_A(Y,A)=0
\quad\text{for every finite right }A\text{-module }Y\text{ with }Ye=0.
\end{equation}
The map $\rho$ is bijective if and only if
\[
\Hom_{A^{\op}}(Z,A)=\Ext^1_{A^{\op}}(Z,A)=0
\quad\text{for every finite left }A\text{-module }Z\text{ with }eZ=0.
\]
If $A$ is Artinian, these equivalences become
\[
\begin{aligned}
\lambda\text{ is bijective}
&\ \Longleftrightarrow\ \Hom_A(S,A)=\Ext^1_A(S,A)=0
\\[-2pt]
&\hspace{2em}\text{for every simple right }S\text{ with }Se=0,\\
\rho\text{ is bijective}
&\ \Longleftrightarrow\ \Hom_{A^{\op}}(L,A)=\Ext^1_{A^{\op}}(L,A)=0
\\[-2pt]
&\hspace{2em}\text{for every simple left }L\text{ with }eL=0.
\end{aligned}
\]
\end{lemma}

\begin{proof}
The second statement is the first one for $A^{\op}$, so we prove the first.
Let $\mathcal{S}$ be the full subcategory of $\mod A$ consisting of the
finite modules $Y$ with $Ye=0$.  The exact functor
$F=(-)e\colon\mod A\to\mod eAe$ has the right adjoint $G=\Hom_{eAe}(Ae,-)$, where
$(h\cdot a)(p)=h(ap)$.  The counit $(GZ)e\to Z$, $h\mapsto h(e)$, is an
isomorphism, and the unit is
\[
\eta_N\colon N\to G(Ne),\qquad \eta_N(n)(p)=np.
\]
By the triangle identity, $F(\eta_N)$ composed with the counit at $Ne$ is
the identity of $Ne$, so $F(\eta_N)$ is an isomorphism. Since $F$ is
exact, $\Kernel\eta_N$ and $\Cokernel\eta_N$ are annihilated by $e$.
They are finite, since $N$ and $G(Ne)=\Hom_{eAe}(Ae,Ne)$ are finite over
$R$. Hence they lie in $\mathcal{S}$. For $Y\in\mathcal{S}$ and $Z\in\mod eAe$ we have
$\Hom_A(Y,GZ)\cong\Hom_{eAe}(Ye,Z)=0$.  Moreover $\Ext^1_A(Y,GZ)=0$: if
$0\to GZ\xrightarrow{a}W\to Y\to0$ is exact, then $Fa$ is an isomorphism,
and the morphism $We\to Z$ obtained from $(Fa)^{-1}$ and the counit
corresponds to a morphism $W\to GZ$ which is a retraction of $a$, as in the
proof of Lemma~\ref{lem:simple-support}(2).

Suppose that $\Hom_A(Y,N)=0=\Ext^1_A(Y,N)$ for every $Y\in\mathcal{S}$.  Then
$\Kernel\eta_N=0$, and the exact sequence
$0\to N\to G(Ne)\to\Cokernel\eta_N\to0$ splits.  Hence $\Cokernel\eta_N$ is
isomorphic to a submodule of $G(Ne)$ lying in $\mathcal{S}$, so it is zero,
and $\eta_N$ is an isomorphism.  Conversely, if $\eta_N$ is an isomorphism
then $N\cong G(Ne)$ satisfies these vanishing conditions.  For $N=A$ the
unit $\eta_A$ is $\lambda$. This proves that $\lambda$ is bijective if and
only if \eqref{eq:ring-corner-test} holds.
If $A$ is Artinian, every module in $\mathcal{S}$ has a finite filtration with simple factors in $\mathcal{S}$, and the long exact
sequences show that the vanishing for all $Y\in\mathcal{S}$ is equivalent to
the vanishing for the simple modules $S$ with $Se=0$.
\end{proof}

\subsection{Reflexive equivalence induced by corners}
\label{subsec:corners}

We prove that $(-)e$ restricts to an equivalence $\refl A\to\refl(eAe)$ if
and only if the maps $\lambda$ and $\rho$ of
Section~\ref{subsec:centralizers} are bijective.
For Artinian algebras, we use Lemma~\ref{lem:centralizer} to express
this condition through Hom and first extensions from simple modules.

\begin{construction}\label{con:minimal-algebra}
Suppose that $A$ is basic and semiperfect. Choose primitive orthogonal
idempotents $e_1,\ldots,e_n$ of $A$ whose sum is $1$, let $J$ be the
radical of $A$, and put $S_i=e_iA/e_iJ$ and $L_i=Ae_i/Je_i$.
Let $\Iref(A)$ consist of the indices $i$ for which at least one of
\[
\Hom_A(S_i,A),\quad\Ext^1_A(S_i,A),\quad
\Hom_{A^{\op}}(L_i,A),\quad\Ext^1_{A^{\op}}(L_i,A)
\]
is nonzero. Put $e_T=\sum_{i\in T}e_i$ for $T\subseteq\{1,\ldots,n\}$,
and set $\emin=e_{\Iref(A)}$ and $\Amin=\emin A\emin$.
\end{construction}

Construction~\ref{con:minimal-algebra} applies to basic Artinian algebras
and to basic module-finite algebras over a henselian local ring, since
these algebras are semiperfect. For a basic finite-dimensional
$\kfield$-algebra, Corollary~\ref{cor:minimal}(2) shows that $\Amin$ is the
unique basic reflexive-minimal algebra in its class; in particular it is
independent of the choices up to isomorphism. By
Theorem~\ref{thm:local-minimum}(3), the same holds for the algebras of that
theorem. For an Artinian algebra, the
next theorem shows that $\Iref(A)$ is the smallest set $T$ for which
$(-)e_T$ restricts to an equivalence $\refl A\to\refl(e_TAe_T)$.

\begin{theorem}\label{thm:corner}
Let $R$ be a commutative Noetherian ring, $A$ a module-finite
$R$-algebra, and $e\in A$ an idempotent.
The following conditions are equivalent.
\begin{enumerate}
\item The functor $(-)e$ restricts to an equivalence
  $\refl A\to\refl(eAe)$.
\item The subcategory $\add(eA)$ is reflexively dense in $\refl A$.
\item The maps $\lambda$ and $\rho$ of Section~\ref{subsec:centralizers} are
  bijective.
\end{enumerate}
If $A$ is basic and Artinian and $e=e_T$, these conditions are
equivalent to $\Iref(A)\subseteq T$.
\end{theorem}

\begin{proof}
\noindent$\textup{(1)}\ \Rightarrow\ \textup{(2)}$:
Evaluation at $eA$ identifies modules over $\add(eA)$ with modules over
$eAe$, and restricts to $\add(eA)\simeq\proj(eAe)$ on representables.
It sends the restricted Yoneda functor to $X\mapsto\Hom_A(eA,X)=Xe$, and
identifies the reflexive subcategories by Lemma~\ref{lem:ref-basic}(3).
Thus (1) says that $\Phi_{\add(eA)}\colon\refl A\to\refl\add(eA)$ is an
equivalence, which is (2).

\noindent$\textup{(2)}\ \Rightarrow\ \textup{(3)}$: Put $\CC=\add(eA)$. By
(2) and Lemma~\ref{lem:density-basic}(2), the functors $\Phi_\CC$ and
$\Phi^\CC$ are fully faithful on $\refl A$, and in particular at the object
$A$. Under evaluation at $eA$, the map
$\End_A(A)\to\Hom(\Phi_\CC(A),\Phi_\CC(A))$ becomes
$\End_A(A)\to\End_{eAe}(Ae)$, which is $\lambda$ under the identification
$\End_A(A)=A$ by left multiplication. Similarly, $\Phi^\CC$ sends $A$ to
$\Hom_A(A,eA)=eA$, and its map on $\End_A(A)$ is $\rho$. Hence $\lambda$
and $\rho$ are bijective.

\noindent$\textup{(3)}\ \Rightarrow\ \textup{(1)}$: Put $B=eAe$. The right
$B$-module $Ae$ decomposes as $Ae=B\oplus(1-e)Ae$, and $\lambda(e)$ is the
projection onto $B$. Hence $\Hom_B(Ae,B)=\lambda(e)\End_B(Ae)$, and
$\lambda$ restricts to a bijection $eA\to\Hom_B(Ae,B)$. Similarly, $\rho$
restricts to a bijection $Ae\to\Hom_{B^{\op}}(eA,B)$. Under these
bijections the evaluation map of $Ae$ is the identity, so $Ae\in\refl B$,
and $\lambda$ identifies $A$ with $\End_B(B\oplus(1-e)Ae)$.
Corollary~\ref{cor:enlargement} therefore gives an equivalence
$\Hom_B(Ae,-)\colon\refl B\to\refl A$. Since $\Hom_B(Ae,N)e\cong
\Hom_B(B,N)\cong N$ naturally in $N$, the functor $(-)e$ sends $\refl A$
into $\refl B$ and is a quasi-inverse of this equivalence.

If $A$ is Artinian and $e=e_T$, then a simple right module $S_i$ satisfies $S_ie=0$ exactly when
$i\notin T$, and similarly for $L_i$.  By Lemma~\ref{lem:centralizer},
condition~(3) is equivalent to
\[
\Hom_A(S_i,A)=\Ext^1_A(S_i,A)=
\Hom_{A^{\op}}(L_i,A)=\Ext^1_{A^{\op}}(L_i,A)=0
\qquad(i\notin T),
\]
that is, $\Iref(A)\subseteq T$.
\end{proof}

\begin{remark}\label{rem:socles}
Let $A$ be as in Construction~\ref{con:minimal-algebra}, and let
$0\to A\to I^0\to I^1\to\cdots$ be a minimal injective coresolution of
$A_A$.  For a simple module $S$ the maps
$\Hom_A(S,I^j)\to\Hom_A(S,I^{j+1})$ vanish by minimality, so
$\Ext^j_A(S,A)\cong\Hom_A(S,I^j)$.  Hence $\Hom_A(S_i,A)$ or
$\Ext^1_A(S_i,A)$ is nonzero exactly when $S_i$ is a direct summand of
$\soc(I^0\oplus I^1)$, and similarly for the left simple modules and the
minimal injective coresolution of ${}_AA$.  Thus $\Iref(A)$ is determined by the
socles of the first two terms of these two coresolutions.
\end{remark}

\subsection{The least reflexively dense subcategory and reconstruction}
\label{subsec:least}

We show that $\add(\emin A)$ is contained in every reflexively dense
subcategory of $\refl A$. By Lemma~\ref{lem:simple-support}(2), it
suffices to prove that $e_iA\in\Sigma(\refl A)$ for $i\in\Iref(A)$.
We then recover every algebra reflexively equivalent to $A$ from $\Amin$.
We work in the following setting, which includes basic finite-dimensional
$\kfield$-algebras and the algebras of Theorem~\ref{thm:local-minimum}.

\begin{setting}\label{set:finite-base}
Let $R$ be a commutative henselian Noetherian local ring and $A$ a basic
module-finite $R$-algebra. Equivalences are
$R$-linear. The algebra $A$ is two-sided Noetherian, and it is semiperfect
because every module-finite algebra over a henselian local ring is
semiperfect \cite[p.~88]{Hash}. The endomorphism ring of a finite
$A$-module is again module-finite over $R$, hence semiperfect; the category
of finite $A$-modules is therefore Krull--Schmidt. We use the idempotents
$e_i$, the simple modules $S_i$ and $L_i$, the set $\Iref(A)$ and the
idempotent $\emin$ of Construction~\ref{con:minimal-algebra}.
The case $R=\kfield$ is that of basic finite-dimensional
$\kfield$-algebras.
\end{setting}

\begin{lemma}\label{lem:simple-functor}
Let $A$ be as in Setting~\ref{set:finite-base}, $\EE=\refl A$,
$i\in\{1,\ldots,n\}$ and $U=e_iA$.
\begin{enumerate}
\item If $\Hom_A(S_i,A)\ne0$ or $\Ext^1_A(S_i,A)\ne0$, then
  $\Hom_{\Mod\EE}(S_U,P_A)\ne0$ or\\ $\Ext^1_{\Mod\EE}(S_U,P_A)\ne0$.
\item If $\Hom_{A^{\op}}(L_i,A)\ne0$ or $\Ext^1_{A^{\op}}(L_i,A)\ne0$, then
  $\Hom_{\Mod\EE^{\op}}(S^U,P^A)\ne0$ or\\
  $\Ext^1_{\Mod\EE^{\op}}(S^U,P^A)\ne0$.
\end{enumerate}
In particular $e_iA\in\Sigma(\refl A)$ for every $i\in \Iref(A)$.
\end{lemma}

\begin{proof}
\textup{(1)} Identify $\Mod(\proj A)$ with $\Mod A$ by evaluation at $A$.  Then
restriction $\iota^*\colon\Mod\EE\to\Mod A$ is $T\mapsto T(A)$, and its
right adjoint, described in the proof of
Lemma~\ref{lem:simple-support}(2), is
$\iota_*N=\Hom_A(-,N)|_\EE$ for $N\in\Mod A$.  In particular $\iota_*Y=P_Y$
for $Y\in\EE$.  A morphism $A\to e_iA$ is a split epimorphism if and only if it
is surjective, that is, if and only if its image is not contained in $e_iJ$.
Hence $\iota^*S_U=e_iA/e_iJ=S_i$, and adjunction gives
$\Hom_{\Mod\EE}(S_U,P_A)\cong\Hom_A(S_i,A)$.

Suppose that $\Ext^1_A(S_i,A)\ne0$, and choose a nonsplit exact sequence
$0\to A\to N\xrightarrow{q}S_i\to0$ in $\mod A$.  Applying the left exact
functor $\iota_*$ gives an exact sequence
$0\to P_A\to\iota_*N\xrightarrow{\iota_*q}\iota_*S_i$.  Let
$\pi\colon e_iA\to S_i$ be the canonical surjection.  Composition with $\pi$
defines a morphism $P_U\to\iota_*S_i$, which vanishes on $\rad_\EE(-,U)$
because radical morphisms $X\to e_iA$ have image in $e_iJ$.  Let
$\sigma\colon S_U\to\iota_*S_i$ be the induced morphism, and let $W$ be the
pullback of $\iota_*q$ along $\sigma$.  This gives a commutative diagram with
exact rows
\[
\begin{CD}
0 @>>> P_A @>>> W @>>> S_U\\
@. @| @VVV @VV{\sigma}V\\
0 @>>> P_A @>>> \iota_*N @>{\iota_*q}>> \iota_*S_i.
\end{CD}
\]
The morphism $W\to S_U$ is surjective: an element of $S_U(X)$ is represented
by some $f\colon X\to e_iA$; since $e_iA$ is projective, $\pi=q\tilde\pi$ for
some $\tilde\pi\colon e_iA\to N$, and $\tilde\pi f\in(\iota_*N)(X)$ is mapped
to $\pi f=\sigma(f)$.  Thus the upper row is an exact sequence
$0\to P_A\to W\to S_U\to0$ in $\Mod\EE$.  Evaluated at $A$, the morphism
$\sigma$ becomes the identity of $S_i$ and $\iota_*q$ becomes $q$, so
$W(A)\cong N$ and the evaluated upper row is the chosen nonsplit sequence.
Since evaluation at $A$ is exact, the upper row does not split, and
$\Ext^1_{\Mod\EE}(S_U,P_A)\ne0$.

\noindent\textup{(2)} The duality $(-)^*\colon\EE\to\refl(A^{\op})$ of
Lemma~\ref{lem:ref-basic}(2) identifies left $\EE$-modules with right
$\refl(A^{\op})$-modules.  It sends $e_iA$ to $Ae_i$, the functor $S^U$ to
the simple functor at $Ae_i$, and $P^A$ to the representable functor of
$A^*\cong{}_AA$.  Since the simple right $A^{\op}$-module at $i$ is $L_i$,
part~(2) is part~(1) for $A^{\op}$.
\end{proof}

The next theorem assumes that $(-)\emin$ restricts to an equivalence
$\refl A\to\refl(\emin A\emin)$. By Theorem~\ref{thm:corner}, this holds
whenever $A$ is Artinian; Theorem~\ref{thm:local-minimum}(2) proves it
under a hypothesis on the localizations of $A$.

\begin{theorem}\label{thm:least}
Let $A$ be as in Setting~\ref{set:finite-base}, and put $e=\emin$.
Suppose that $(-)e$ restricts to an equivalence $\refl A\to\refl(eAe)$.
\begin{enumerate}
\item The subcategory $\add(eA)$ is the least element of $\rd(\refl A)$.
\item $\Sigma(\refl A)=\{e_iA\mid i\in \Iref(A)\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(1)} Theorem~\ref{thm:corner} gives $\add(eA)\in\rd(\refl A)$.  By
Lemma~\ref{lem:simple-functor}, every $e_iA$ with $i\in \Iref(A)$ lies in $\Sigma(\refl A)$,
so by Lemma~\ref{lem:simple-support}(2) every reflexively dense subcategory contains $\add(eA)$.

\noindent\textup{(2)} Lemma~\ref{lem:simple-support}(2) applied to $\add(eA)$ shows that
every object of $\Sigma(\refl A)$ is isomorphic to some $e_iA$ with
$i\in \Iref(A)$, and the converse is Lemma~\ref{lem:simple-functor}.
\end{proof}

If $\add(eA)$ is the least element of $\rd(\refl A)$, we can describe
every algebra reflexively equivalent to $A$ as an endomorphism algebra
over $eAe$. The following proposition applies both over fields and over
the local rings of Theorem~\ref{thm:local-minimum}.

\begin{proposition}\label{prop:reconstruct}
Let $A$ be as in Setting~\ref{set:finite-base}. Suppose that
$\add(eA)$ is the least element of $\rd(\refl A)$ for an idempotent $e$.
Put $\Gamma=eAe$.
\begin{enumerate}
\item The algebra $\Gamma$ is basic and reflexive-minimal, and
 $\proj\Gamma$ is the least element of $\rd(\refl\Gamma)$.
 Its Morita equivalence class $[\Gamma]$ is the least element under $\leref$ among
 module-finite $R$-algebras reflexively equivalent to $A$.
\item A module-finite $R$-algebra $B$ is reflexively equivalent to $A$ if and only if
 $B\cong\End_\Gamma(\Gamma\oplus X)$ for some $X\in\refl\Gamma$.
 For every equivalence $F\colon\refl B\to\refl\Gamma$, the module
 $\Gamma$ is a direct summand of $F(B)$.
\item Up to $R$-algebra isomorphism, $\Gamma$ is the unique basic
 reflexive-minimal algebra in the reflexive equivalence class of $A$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} By Theorem~\ref{thm:corner}, the functor $(-)e$ gives an
 equivalence $\refl A\to\refl\Gamma$ sending $\add(eA)$ to
 $\proj\Gamma$. By Lemma~\ref{lem:density-basic}(3),
 $\proj\Gamma$ is the least element of $\rd(\refl\Gamma)$.
 The module $eA$ is a summand of the
 basic module $A$, so its endomorphism algebra $\Gamma$ is basic. It is
 module-finite over $R$, hence semiperfect, so
 Definition~\ref{def:reflexive-minimal} applies to it.
 If $f\in\Gamma$ is an idempotent and $(-)f$ restricts to an equivalence
 $\refl\Gamma\to\refl(f\Gamma f)$, then
 $\add(f\Gamma)$ is reflexively dense by Theorem~\ref{thm:corner}.
 Since $\proj\Gamma$ is the least element of $\rd(\refl\Gamma)$, we
 get $\add(f\Gamma)=\proj\Gamma$, so $\Gamma f\Gamma=\Gamma$.
 For any module-finite $R$-algebra $B$ and any equivalence
 $F\colon\refl B\to\refl\Gamma$, the subcategory
 $\add F(B)$ is reflexively dense by
 Lemma~\ref{lem:density-basic}(3),(5), and therefore contains $\proj\Gamma$.
 Thus $F^{-1}$ sends $\proj\Gamma$ into $\proj B$, proving
 $[\Gamma]\leref[B]$.

\noindent\textup{(2)} For an equivalence $F\colon\refl B\to\refl\Gamma$,
 the subcategory $\add F(B)$ is reflexively dense by
 Lemma~\ref{lem:density-basic}(3),(5). It contains $\proj\Gamma$ by (1).
 Since $\Gamma$ is basic and the categories are Krull--Schmidt,
 $F(B)\cong\Gamma\oplus X$ for some $X\in\refl\Gamma$.
 Full faithfulness gives $B\cong\End_\Gamma(\Gamma\oplus X)$.
 Conversely, every such endomorphism algebra is reflexively equivalent
 to $\Gamma$ by Corollary~\ref{cor:enlargement}, and hence to $A$.

\noindent\textup{(3)} Suppose that $B$ is basic and reflexive-minimal and
 choose $F$ as in (2). The projection of $F(B)=\Gamma\oplus X$ onto
 $\Gamma$ corresponds to an idempotent $f\in B$.
 The equivalence $F$ identifies $\add(fB)$ with $\proj\Gamma$, so
 $\add(fB)$ is reflexively dense. By Theorem~\ref{thm:corner} and
 reflexive-minimality, $f$ is full. Thus $B$ is Morita equivalent to
 $fBf\cong\Gamma$. Basicness gives $B\cong\Gamma$.
\end{proof}

For a basic finite-dimensional $\kfield$-algebra $A$, Theorem~\ref{thm:corner} shows
that $(-)\emin$ restricts to an equivalence $\refl A\to\refl\Amin$.
Thus Theorem~\ref{thm:least} and Proposition~\ref{prop:reconstruct}
apply and give the following description of its reflexive equivalence class.

\begin{theorem}\label{thm:main-algebra}
Let $A$ and $B$ be finite-dimensional $\kfield$-algebras, and suppose that $A$ is
basic.
\begin{enumerate}
\item If $B$ is basic, then $A$ and $B$ are reflexively equivalent if and
  only if $\Amin\cong \rmin{B}$.
\item Put $\Lambda=\Amin$.  Then $B$ is reflexively equivalent to $A$ if and
  only if $B\cong\End_\Lambda(\Lambda\oplus X)$ for some $X\in\refl\Lambda$.
  Moreover, for every equivalence $F\colon\refl B\to\refl\Lambda$ the module
  $\Lambda$ is isomorphic to a direct summand of $F(B)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(1)} By Theorem~\ref{thm:least} and
Proposition~\ref{prop:reconstruct}(1),(3), $\Amin$ is the unique basic
reflexive-minimal algebra in the reflexive equivalence class of $A$, and
likewise for $B$.
Thus $\refl A\simeq\refl B$ implies $\Amin\cong\rmin{B}$.
Conversely, this isomorphism and Theorem~\ref{thm:corner} give
$\refl A\simeq\refl\Amin\simeq\refl\rmin{B}\simeq\refl B$.

\noindent\textup{(2)} Apply Proposition~\ref{prop:reconstruct}(2).
\end{proof}

For an arbitrary finite-dimensional $\kfield$-algebra $A$ we put $\Amin=\rmin{B}$ for a
basic algebra $B$ Morita equivalent to $A$.  By
Proposition~\ref{prop:reconstruct}(3), $\Amin$ is well defined up to isomorphism,
independently of the choice of $B$ and of its idempotents, and $A$ is
reflexively equivalent to $\Amin$ by Theorem~\ref{thm:corner}.

\begin{corollary}\label{cor:minimal}
Let $A$ be a basic finite-dimensional $\kfield$-algebra.
\begin{enumerate}
\item Let $n$ be the number of simple $A$-modules up to isomorphism. The
 following conditions are equivalent.
 \begin{enumerate}
 \item $A$ is reflexive-minimal.
 \item $\Iref(A)=\{1,\ldots,n\}$.
 \item $A\cong\Amin$.
 \end{enumerate}
\item The class $[\Amin]$ is the least element under $\leref$ in the
 reflexive equivalence class of $A$. Up to isomorphism, $\Amin$ is the
 unique basic reflexive-minimal algebra in that class. It is also the
 unique basic algebra in that class with the least number of simple modules.
\item If $A$ is local, then $A\cong\Amin$.
\item $\Iref(\Amin)$ consists of all indices of the simple modules of $\Amin$, that is,
  $\rmin{(\Amin)}\cong\Amin$.
\end{enumerate}
\end{corollary}

\begin{proof}
\textup{(1)} $\textup{(a)}\ \Leftrightarrow\ \textup{(b)}$:
For every idempotent $e\in A$ there is a subset $T$ with $eA\cong e_TA$,
since $eA$ is isomorphic to a direct sum of pairwise nonisomorphic
summands $e_iA$ of $A$. The ideal $AeA$ and the subcategory $\add(eA)$
depend only on the isomorphism class of $eA$. Hence, by
Definition~\ref{def:reflexive-minimal} and
Theorem~\ref{thm:corner}, the algebra $A$ is reflexive-minimal if and only
if $e_T$ is full for every $T$ such that $(-)e_T$ restricts to an
equivalence $\refl A\to\refl(e_TAe_T)$. Since $A$ is basic, $e_T$
is full exactly when $T=\{1,\ldots,n\}$. By Theorem~\ref{thm:corner},
$(-)e_T$ restricts to such an equivalence exactly when
$\Iref(A)\subseteq T$. Thus $A$ is reflexive-minimal if and only if
$\Iref(A)=\{1,\ldots,n\}$.

\noindent$\textup{(b)}\ \Rightarrow\ \textup{(c)}$: In this case
$\emin=1$ and $\Amin=A$.

\noindent$\textup{(c)}\ \Rightarrow\ \textup{(b)}$: The algebra $\Amin$
has $|\Iref(A)|$ simple modules up to isomorphism, so $A\cong\Amin$
forces $|\Iref(A)|=n$.

\noindent\textup{(2)} By Proposition~\ref{prop:reconstruct}(1),(3), the
class $[\Amin]$ is the least element and $\Amin$ is the unique basic
reflexive-minimal algebra.
By Theorem~\ref{thm:main-algebra}(2), every algebra in the class is isomorphic
to $\End_\Lambda(\Lambda\oplus X)$ with $\Lambda=\Amin$.  Its number of
simple modules is the number of isomorphism classes of indecomposable
direct summands of $\Lambda\oplus X$.  This number is at least that of
$\Lambda$, with equality if and only if $X\in\proj\Lambda$, in which case
$\End_\Lambda(\Lambda\oplus X)$ is Morita equivalent to $\Lambda$ and is
isomorphic to $\Lambda$ if it is basic.

\noindent\textup{(3)} The module $A_A$ has a simple
submodule, which is isomorphic to $S_1$, so $\Iref(A)=\{1\}$.

\noindent\textup{(4)} The algebra $\Amin$ is reflexive-minimal by (2).
Apply (1) to $\Amin$.
\end{proof}

\subsection{Computing reflexive-minimal algebras}
\label{subsec:examples-minimal}

We compute reflexive-minimal algebras over an arbitrary field $\kfield$.
We obtain $\Iref(A)$ from the minimal injective coresolutions of
$A_A$ and ${}_AA$ using Remark~\ref{rem:socles}, and then apply
Theorem~\ref{thm:main-algebra} to decide reflexive equivalence.

\begin{example}\label{ex:three-cycle}
Let $A=\kfield Q/(bc,ca)$, where
\[
\begin{tikzcd}[column sep=large,row sep=large]
1 \arrow[r,"a"] & 2 \arrow[dl,"b"]\\
3 \arrow[u,"c"] &
\end{tikzcd}
\]
A minimal injective coresolution of $A_A$ begins
\[
0\longrightarrow A\longrightarrow
\substack{3\\1}\oplus\left(\substack{1\\2\\3}\right)^{\oplus2}
\longrightarrow\substack{3\\1}\longrightarrow\cdots.
\]
The assignment $e_1\leftrightarrow e_3$, $e_2\mapsto e_2$,
$a\leftrightarrow b$, $c\mapsto c$ defines an anti-automorphism of $A$,
so the minimal injective coresolution of ${}_AA$ is obtained by
interchanging labels $1$ and $3$.
Thus $\Iref(A)=\{1,3\}$. With $\emin=e_1+e_3$, $u=ab$ and $v=c$, we obtain
\begin{equation}\label{eq:common-minimum}
\Amin\cong\Lambda:=\kfield
\left(\begin{tikzcd}[column sep=large,ampersand replacement=\&]
1\arrow[r,shift left,"u"]\&3\arrow[l,shift left,"v"]
\end{tikzcd}\right)/(uv,vu).
\end{equation}
Thus $\refl A\simeq\refl\Lambda$.
\end{example}

\begin{example}\label{ex:four-cycle}
Let $B=\kfield Q'/(bc,da)$, where
\[
\begin{tikzcd}[column sep=large,row sep=large]
1\arrow[r,"a"]&2\arrow[d,"b"]\\
4\arrow[u,"d"]&3\arrow[l,"c"]
\end{tikzcd}
\]
A minimal injective coresolution of $B_B$ begins
\[
0\longrightarrow B\longrightarrow
\left(\substack{1\\2\\3}\right)^{\oplus2}\oplus
\left(\substack{3\\4\\1}\right)^{\oplus2}
\longrightarrow\substack{1\\2\\3}\oplus\substack{3\\4\\1}
\longrightarrow\cdots.
\]
The assignment $e_1\leftrightarrow e_3$, $e_2\mapsto e_2$, $e_4\mapsto e_4$,
$a\leftrightarrow b$, $c\leftrightarrow d$ defines an anti-automorphism of
$B$, so interchanging labels $1$ and $3$ again gives the minimal injective
coresolution of ${}_BB$.
Reading the socles gives $\Iref(B)=\{1,3\}$. The corner on these vertices is
$\rmin{B}\cong\Lambda$ from \eqref{eq:common-minimum}, with arrows
$u=ab$ and $v=cd$. Therefore
\[
\refl A\simeq\refl B
\]
for the algebra $A$ of Example~\ref{ex:three-cycle}.
The algebras $A$ and $B$ are not Morita equivalent, since they have three
and four simple modules, respectively.
\end{example}

The following hereditary example shows that the last assertion of
Theorem~\ref{thm:corner} fails if the $\Ext^1$ conditions are omitted
from the definition of $\Iref(A)$.

\begin{example}\label{ex:distinct-minima}
Let $H$ be the path algebra of $1\xrightarrow{a}2\xrightarrow{b}3$.
Its minimal injective coresolution is
\[
0\longrightarrow H\longrightarrow
\left(\substack{1\\2\\3}\right)^{\oplus3}
\longrightarrow 1\oplus\substack{1\\2}\longrightarrow0.
\]
All three indices occur in the socles of these two terms, so
$\Iref(H)=\{1,2,3\}$ and $\rmin{H}=H$. In particular,
$\Ext^1_H(S_2,H)\cong\kfield$, although both $\Hom_H(S_2,H)$ and
$\Hom_{H^{\op}}(L_2,H)$ vanish. The Hom tests alone select
$T=\{1,3\}$, since the right socle of $H$ is a sum of copies of $S_3$ and
the left socle is a sum of copies of $L_1$. By Theorem~\ref{thm:corner},
the functor $(-)e_T$ with $T=\{1,3\}$ does not restrict to an equivalence
$\refl H\to\refl(e_THe_T)$.
\end{example}

The next example distinguishes reflexive-minimality from reflexive-rigidity
within one reflexive equivalence class.

\begin{example}\label{ex:dual-numbers}
Let $\Delta=\kfield[x]/(x^2)$, $S=\Delta/(x)$ and
$\Gamma=\End_\Delta(\Delta\oplus S)$, as in
Example~\ref{ex:completion-vs-mod}. With $e_1,e_2$ corresponding to
$\Delta,S$, respectively, $\Gamma$ has quiver
$1\xrightarrow{a}2\xrightarrow{b}1$ and relation $ba=0$.
A minimal injective coresolution of $\Gamma_\Gamma$ begins
\[
0\longrightarrow\Gamma\longrightarrow
\left(\substack{1\\2\\1}\right)^{\oplus2}
\longrightarrow\substack{1\\2\\1}\longrightarrow\cdots.
\]
The left coresolution has the same layers, since interchanging $a$ and $b$
defines an anti-automorphism fixing the vertices. Hence
\[
\Iref(\Gamma)=\{1\},\qquad
\rmin{\Gamma}=e_1\Gamma e_1\cong\Delta.
\]
Since $\Delta$ is local, $\rmin{\Delta}=\Delta$ by
Corollary~\ref{cor:minimal}(3), and since $\Delta$ is self-injective,
$\refl\Delta=\mod\Delta=\add(\Delta\oplus S)$ by Lemma~\ref{lem:ref-basic}(4)
and Example~\ref{ex:completion-vs-mod}.
Theorem~\ref{thm:main-algebra} therefore gives $\refl\Gamma\simeq\refl\Delta$
and shows that $\Delta$ and $\Gamma$ are the only basic algebras in this class.
By Theorem~\ref{thm:least}(1), every reflexively dense subcategory
contains $\add\Delta$, and $\refl\Delta$ itself is reflexively dense
by Lemma~\ref{lem:density-basic}(1). Thus $\rd(\refl\Delta)$ is the
two-element chain
\[
\add\Delta\subset\add(\Delta\oplus S).
\]
These subcategories are equivalent to $\proj\Delta$ and $\proj\Gamma$,
respectively, and $\Gamma$ is reflexive-rigid by
Proposition~\ref{prop:generator}(1). Thus $\Delta$ is reflexive-minimal but is not reflexive-rigid,
whereas $\Gamma$ is reflexive-rigid but is not reflexive-minimal.
\end{example}

\section{Module categories and local base rings}
\label{sec:applications}

We first describe reflexive equivalence classes whose completions are
module categories; Proposition~\ref{prop:abelian-ref}, which says when
$\refl B$ is abelian, is also used in the proof of
Theorem~\ref{thmi:local}. We then prove Theorem~\ref{thmi:local}, which extends
Theorem~\ref{thmi:minimal} to module-finite algebras over local rings,
compute examples over discrete valuation rings, and give examples in which
least or minimal reflexively dense subcategories do not exist.

\subsection{Module categories}
\label{subsec:module-categories}

Dominant dimension characterizes when the category of reflexive modules
is abelian and, for finite-dimensional algebras, when it is a module
category. For a two-sided Noetherian ring $B$, the condition
$\domdim B\ge2$ means that the first two terms in the minimal injective
coresolution of $B_B$ are projective. This condition is
left--right symmetric \cite[p.~275, Theorem]{Hos}.

\begin{proposition}[{\cite[Theorem~3.19, Theorem~4.1 and Proposition~4.2]{Han}}]
\label{prop:abelian-ref}
For a two-sided Noetherian ring $B$, the category $\refl B$ is abelian
if and only if $\domdim B\ge2$. Such a ring is Artinian by a result of
Sumioka, recalled in \cite[Proposition~7]{IS}.
For a finite-dimensional $\kfield$-algebra $A$, the following are equivalent:
\begin{enumerate}
\item $\domdim A\ge2$;
\item $\refl A\simeq\mod B$ for some finite-dimensional $\kfield$-algebra $B$;
\item $A\cong\End_B(M)$ for a generator-cogenerator $M\in\mod B$ over
 some finite-dimensional $\kfield$-algebra $B$.
\end{enumerate}
If $A\cong\End_B(M)$ as in \textup{(3)}, then $\Hom_B(M,-)$ induces an
equivalence $\mod B\to\refl A$.
\end{proposition}

Hanihara's reflexive modules are those of Definition~\ref{def:ref}.
The first assertion is \cite[Theorem~3.19]{Han}. The equivalence
$\textup{(1)}\Leftrightarrow\textup{(3)}$ is the Morita--Tachikawa
correspondence \cite[Theorem~4.1]{Han}, and $\textup{(3)}\Rightarrow\textup{(2)}$
with the last sentence is \cite[Proposition~4.2]{Han}. Finally,
$\textup{(2)}\Rightarrow\textup{(1)}$ follows from the first assertion,
since $\mod B$ is abelian.

For a finite-dimensional algebra $B$, the next proposition describes the
reflexively dense subcategories of $\mod B$ by functorial finiteness. Unlike
Proposition~\ref{prop:coherent-approximation}, it does not assume that the
subcategory contains a given reflexively dense subcategory.

\begin{proposition}\label{thm:module-category}
Let $B$ be a finite-dimensional $\kfield$-algebra.
A subcategory $\CC\subseteq\mod B$ is reflexively dense in $\mod B$ if
and only if $\add(B\oplus DB)\subseteq\CC$ and
$\CC$ is functorially finite in $\mod B$.
\end{proposition}

\begin{proof}
Suppose that $\CC$ contains $B$ and $DB$ and is functorially finite.  We
verify the hypotheses of Proposition~\ref{prop:density}(2) for
$\VV=\mod B$; kernels exist in $\mod B$.  Let
$\theta\colon\Phi_\CC(Y)\to\Phi_\CC(Z)$ be a morphism.  Its component at $B$ is a
$B$-linear map $g\colon Y\to Z$, by naturality with respect to
$\End_B(B)=B$.  For $X\in\CC$ choose an epimorphism $p\colon B^m\to X$;
naturality with respect to $p$ and injectivity of $\Hom_B(p,Z)$ show that
$\theta_X(f)=g\circ f$ for every $f\colon X\to Y$. Hence $\Phi_\CC$ is full, and it is faithful by
evaluation at $B$.  The dual argument, using monomorphisms into $(DB)^m$,
shows that $\Phi^\CC$ is fully faithful.  A right $\CC$-approximation $U_0\to Y$ is
surjective because $B\in\CC$; choosing a right $\CC$-approximation $U_1$ of its
kernel gives a presentation $P_{U_1}\to P_{U_0}\to\Phi_\CC(Y)\to0$.  Dually a left
$\CC$-approximation is injective because $DB\in\CC$, and approximating its
cokernel gives a presentation of $\Phi^\CC(Y)$.  Hence $\CC\in\rd(\mod B)$.

Conversely, let $\CC\in\rd(\mod B)$ and $Y\in\mod B$.  A presentation
$P_{U_1}\to P_{U_0}\to \Phi_\CC(Y)\to0$ comes from morphisms
$U_1\to U_0\xrightarrow{q}Y$, and $q$ is a right $\CC$-approximation.  For
$Z\in\mod B$, full faithfulness of $\Phi_\CC$ identifies $\Hom_B(Y,Z)$ with the
morphisms $U_0\to Z$ vanishing on $U_1$, so $q$ is a cokernel of
$U_1\to U_0$ in $\mod B$.  In particular $q$ is surjective, and if $Y$ is
projective then $q$ splits and $Y\in\CC$.  By Lemma~\ref{lem:density-basic}(2)
the same argument applies to $Y\mapsto\Hom_B(Y,-)|_\CC$, giving left
approximations and showing that $\CC$ contains the injective modules.
Thus $\CC$ is functorially finite and contains $\add(B\oplus DB)$.
\end{proof}

The next corollary describes the reflexive equivalence classes whose
reflexive completions are module categories. By
Proposition~\ref{prop:abelian-ref}, these are the classes of the
finite-dimensional algebras $A$ with $\domdim A\ge2$.

\begin{corollary}\label{cor:module-minimum}
Let $B$ be a finite-dimensional $\kfield$-algebra, let $G$ be a basic
additive generator of $\add(B\oplus DB)$, and put $\Gamma=\End_B(G)$. Then
$\Hom_B(G,-)$ induces an equivalence $\mod B\to\refl\Gamma$, the algebra
$\Gamma$ is reflexive-minimal with $\Gamma\cong\rmin{\Gamma}$, and a
finite-dimensional $\kfield$-algebra is reflexively equivalent to $\Gamma$
if and only if it is isomorphic to $\End_B(M)$ for a generator-cogenerator
$M\in\mod B$.
\end{corollary}

\begin{proof}
By Proposition~\ref{thm:module-category}, the functor $\Hom_B(G,-)$
induces an equivalence $\mod B\to\refl\Gamma$, and $\add G$ is the least
reflexively dense subcategory of $\mod B$. The equivalence sends $\add G$
to $\proj\Gamma$, so $\proj\Gamma$ is the least element of
$\rd(\refl\Gamma)$ by Lemma~\ref{lem:density-basic}(3). Since $G$ is
basic, $\Gamma$ is basic, so Proposition~\ref{prop:reconstruct}(1), applied
to $\Gamma$ with $e=1$, shows that $\Gamma$ is reflexive-minimal, and
$\Gamma\cong\rmin{\Gamma}$ by Corollary~\ref{cor:minimal}(1). By
Theorem~\ref{thm:main-algebra}, the algebras reflexively equivalent to
$\Gamma$ are exactly the algebras $\End_\Gamma(\Gamma\oplus X')$ with
$X'\in\refl\Gamma$. Transporting along $\Hom_B(G,-)$, which sends $G$ to
$\Gamma$, these are the algebras $\End_B(G\oplus X)$ with $X\in\mod B$,
that is, the endomorphism algebras of the generator-cogenerators of
$\mod B$.
\end{proof}

\subsection{Module-finite algebras over local rings}
\label{subsec:local-base}

We prove Theorem~\ref{thmi:local}. Its hypothesis concerns the
localizations $\Lambda_{\mathfrak p}=\Lambda\otimes_RR_{\mathfrak p}$ at the
nonmaximal primes $\mathfrak p$ of the base ring $R$. We first show that an $R$-linear equivalence
$\refl\Lambda\simeq\refl\Gamma$ induces equivalences after localization
at every prime of $R$. Consequently, the hypothesis depends only on the
reflexive equivalence class of $\Lambda$.

\begin{proposition}\label{prop:localization}
Let $R$ be a commutative Noetherian ring and $\Lambda,\Gamma$ module-finite
$R$-algebras. An $R$-linear equivalence $\refl\Lambda\simeq\refl\Gamma$
induces an $R_{\mathfrak p}$-linear equivalence
$\refl\Lambda_{\mathfrak p}\simeq\refl\Gamma_{\mathfrak p}$ for every
prime ideal $\mathfrak p$ of $R$. Consequently
\[
\domdim\Lambda_{\mathfrak p}\ge2
\quad\Longleftrightarrow\quad
\domdim\Gamma_{\mathfrak p}\ge2
\]
whenever these localized algebras are nonzero; one is zero if and only
if the other is zero.
\end{proposition}

\begin{proof}
Let $F\colon\refl\Lambda\to\refl\Gamma$ be an equivalence and put
$\Omega=\End_\Gamma(\Gamma\oplus F\Lambda)$. The projection idempotents
onto $\Gamma$ and $F\Lambda$ have corners isomorphic to $\Gamma$ and
$\Lambda$, respectively. By Proposition~\ref{prop:adjoin}(1) and
Lemma~\ref{lem:density-basic}(3),(5), the subcategory
$\add(\Gamma\oplus F\Lambda)$ is reflexively dense in $\refl\Gamma$, and
under the resulting equivalence $\refl\Gamma\simeq\refl\Omega$ the
subcategories $\proj\Gamma$ and $F(\proj\Lambda)$ correspond to the
subcategories $\add(e\Omega)$ for the two idempotents $e$. Both are
reflexively dense in $\refl\Omega$. The two maps $\lambda$ and $\rho$ of
Section~\ref{subsec:centralizers} for each idempotent are therefore
isomorphisms by Theorem~\ref{thm:corner}. Since Hom between finite modules commutes
with localization, all four maps remain isomorphisms after
localization at $\mathfrak p$. Apply Theorem~\ref{thm:corner} over
$R_{\mathfrak p}$ to obtain the claimed equivalence. The assertion on
dominant dimension follows from Proposition~\ref{prop:abelian-ref},
since being abelian is preserved by equivalence. A ring $B$ satisfies
$\refl B=0$ if and only if $B=0$, which proves the last assertion.
\end{proof}

Let $\Lambda$ be a basic module-finite algebra over a henselian Noetherian
local ring. By Lemma~\ref{lem:centralizer} and Theorem~\ref{thm:corner},
whether $(-)e_T$ restricts to an equivalence
$\refl\Lambda\to\refl(e_T\Lambda e_T)$ depends on Hom and $\Ext^1$ into
$\Lambda$ from all finite modules annihilated by $e_T$, on both sides. The
condition $\Iref(\Lambda)\subseteq T$ tests only the simple modules among
them. If $\Lambda$ is Artinian, this suffices because these modules have
finite length. Part~(2) of the next theorem proves that it also suffices under a
hypothesis on the nonmaximal localizations of $\Lambda$; parts~(3)
and~(4) then follow from Theorem~\ref{thm:least} and
Proposition~\ref{prop:reconstruct}.

\begin{theorem}\label{thm:local-minimum}
Let $(R,\mathfrak m)$ be a commutative henselian Noetherian local ring and
$\Lambda\ne0$ a module-finite $R$-algebra. Suppose
$\domdim\Lambda_{\mathfrak p}\ge2$ whenever
$\mathfrak p\ne\mathfrak m$ and $\Lambda_{\mathfrak p}\ne0$.
Equivalences are $R$-linear.
\begin{enumerate}
\item $\dim(R/\operatorname{ann}_R\Lambda)\le1$.
\item Suppose $\Lambda$ is basic. Choose primitive orthogonal idempotents
 $e_1,\ldots,e_n$ with sum $1$, and define $\Iref(\Lambda)$ as in
 Construction~\ref{con:minimal-algebra}. For $T\subseteq\{1,\ldots,n\}$,
 the functor $(-)e_T$ restricts to an equivalence
 $\refl\Lambda\to\refl(e_T\Lambda e_T)$ if and only if $\Iref(\Lambda)\subseteq T$.
\item Suppose $\Lambda$ is basic. Put $e=\emin$ and
 $\Lambda_{\min}=e\Lambda e$.
 Then $\add(e\Lambda)$ is the least element of $\rd(\refl\Lambda)$.
 The class $[\Lambda_{\min}]$ is the least Morita equivalence class under $\leref$
 in the reflexive equivalence class of $\Lambda$, and
 $\Lambda_{\min}$ is the unique basic reflexive-minimal algebra in that
 class, up to $R$-algebra isomorphism. A module-finite $R$-algebra $B$ is reflexively
 equivalent to $\Lambda$ if and only if
 $B\cong\End_{\Lambda_{\min}}(\Lambda_{\min}\oplus X)$ for some
 $X\in\refl\Lambda_{\min}$.
\item Suppose $\Lambda$ is not basic, and let $\Lambda'$ be a basic
 algebra Morita equivalent to $\Lambda$. Then $\Lambda'$ satisfies the
 hypothesis and is reflexively equivalent to $\Lambda$. Put
 $\Lambda_{\min}=\Lambda'_{\min}$, which is well defined up to
 $R$-algebra isomorphism. Then $[\Lambda_{\min}]$ is the least Morita equivalence class
 under $\leref$ in the reflexive equivalence class of $\Lambda$,
 $\Lambda_{\min}$ is the unique basic reflexive-minimal algebra in that
 class, and a module-finite $R$-algebra $B$ is reflexively equivalent to
 $\Lambda$ if and only if
 $B\cong\End_{\Lambda_{\min}}(\Lambda_{\min}\oplus X)$ for some
 $X\in\refl\Lambda_{\min}$.
\item The hypothesis on the localizations $\Lambda_{\mathfrak p}$ is
 invariant under $R$-linear reflexive
 equivalence. If a nonzero module-finite $R$-algebra $B$ also satisfies it, then
 $\refl B\simeq\refl\Lambda$ if and only if
 $\Lambda_{\min}\cong B_{\min}$ as $R$-algebras.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(1)} By Proposition~\ref{prop:abelian-ref}, each nonzero
$\Lambda_{\mathfrak p}$ with $\mathfrak p\ne\mathfrak m$ is Artinian.
Put $\overline R=R/\operatorname{ann}_R\Lambda$. For a nonmaximal
prime $\mathfrak q$ of $\overline R$, the algebra $\Lambda_{\mathfrak q}$ is
Artinian and finite faithful over $\overline R_{\mathfrak q}$.
Let $\mathfrak n$ be the maximal ideal of $\overline R_{\mathfrak q}$.
The descending sequence $\mathfrak n^r\Lambda_{\mathfrak q}$ stabilizes.
Nakayama's lemma gives $\mathfrak n^r\Lambda_{\mathfrak q}=0$ for some $r$,
and faithfulness gives $\mathfrak n^r=0$. Every nonmaximal prime of
$\overline R$ therefore has height zero, proving the assertion.

\noindent\textup{(2)} Replace $R$ by $\overline R$, which is again a
henselian Noetherian local ring; the hypothesis on $\Lambda$ is unchanged,
since the localizations of $\Lambda$ at primes of $\overline R$ are those at
the corresponding primes of $R$. By
Lemma~\ref{lem:centralizer} and Theorem~\ref{thm:corner}, $(-)e_T$
restricts to an equivalence
$\refl\Lambda\longrightarrow\refl(e_T\Lambda e_T)$ if and only if
\begin{equation}\label{eq:local-corner-vanishing}
\Hom_\Lambda(Y,\Lambda)=\Ext^1_\Lambda(Y,\Lambda)=0
\quad\text{for every finite }Y\text{ with }Ye_T=0,
\end{equation}
and the analogous condition holds for left modules.
Necessity of $\Iref(\Lambda)\subseteq T$ follows by taking simple modules.
For sufficiency assume this inclusion. If $\dim R=0$, all finite
$\Lambda$-modules have finite length, so Lemma~\ref{lem:centralizer} applies.

Suppose $\dim R=1$. Choose $t\in\mathfrak m$ with
$\sqrt{tR}=\mathfrak m$. The assumed equalities
$\Hom_\Lambda(S_i,\Lambda)=\Ext^1_\Lambda(S_i,\Lambda)=0$ for $i\notin T$
extend by induction to every finite-length module annihilated by $e_T$.
For a finite module $Y$ with $Ye_T=0$, let $Y_{\mathrm{tor}}$ be its
$t$-power torsion submodule and put $Y'=Y/Y_{\mathrm{tor}}$.
Both $Y_{\mathrm{tor}}$ and $Y'/tY'$ have finite length and are
annihilated by $e_T$. Applying
$\Hom_\Lambda(-,\Lambda)$ to
\[
0\longrightarrow Y'\xrightarrow{t}Y'\longrightarrow Y'/tY'\longrightarrow0
\]
shows that $t$ acts surjectively on $\Hom_\Lambda(Y',\Lambda)$ and
injectively on $\Ext^1_\Lambda(Y',\Lambda)$. Nakayama's lemma gives
$\Hom_\Lambda(Y',\Lambda)=0$.

Write $R_t=R[t^{-1}]$. This is a zero-dimensional Noetherian ring, hence
an Artinian ring. Its finitely many local factors are $R_{\mathfrak p}$ for
the primes not containing $t$, all of which are nonmaximal in $R$.
Consequently $\Lambda_t$ is a finite product of the nonzero
$\Lambda_{\mathfrak p}$ occurring in the hypothesis. Each factor has
dominant dimension at least two by hypothesis, so
the minimal injective coresolution
$0\to\Lambda_t\to I^0\to I^1\to\cdots$ has $I^0,I^1\in\proj\Lambda_t$.
Localization gives $\Hom_{\Lambda_t}(Y'_t,\Lambda_t)=0$, so
\[
\Hom_{\Lambda_t}(Y'_t,I^0)=\Hom_{\Lambda_t}(Y'_t,I^1)=0,
\qquad \Ext^1_{\Lambda_t}(Y'_t,\Lambda_t)=0.
\]
Since $\Ext^1_\Lambda(Y',\Lambda)_t\cong\Ext^1_{\Lambda_t}(Y'_t,\Lambda_t)$, the
finite $R$-module $\Ext^1_\Lambda(Y',\Lambda)$ is thus both $t$-power
torsion and $t$-torsionfree, so it vanishes. The sequence
$0\to Y_{\mathrm{tor}}\to Y\to Y'\to0$ proves
\eqref{eq:local-corner-vanishing}. Since the condition
$\domdim\Lambda_{\mathfrak p}\ge2$ is left--right symmetric, the same
argument applies to left modules.

\noindent\textup{(3)} By (2), $(-)e$ restricts to an equivalence
$\refl\Lambda\to\refl\Lambda_{\min}$. Theorem~\ref{thm:least} shows that
$\add(e\Lambda)$ is the least element of $\rd(\refl\Lambda)$.
The remaining assertions are Proposition~\ref{prop:reconstruct}(1)--(3).

\noindent\textup{(4)} Since $\Lambda$ is semiperfect, a basic algebra
$\Lambda'$ Morita equivalent to $\Lambda$ exists, and it is module-finite
over $R$. A Morita equivalence induces an $R$-linear equivalence
$\refl\Lambda\simeq\refl\Lambda'$, as in the proof of
Proposition~\ref{prop:reflexive-order}(1). By
Proposition~\ref{prop:localization}, $\Lambda'$ satisfies the hypothesis.
The last three assertions of (3) for $\Lambda'$ concern the reflexive
equivalence class of $\Lambda'$, which is that of $\Lambda$; they give
the three assertions of (4). Since $\Lambda'_{\min}$ is the unique basic
reflexive-minimal algebra in this class, it does not depend on the choice
of $\Lambda'$.

\noindent\textup{(5)} Proposition~\ref{prop:localization} gives invariance
of the hypothesis. The equivalence criterion follows from (3) and (4),
since an equivalence identifies least reflexively dense subcategories and
hence the endomorphism algebras of their basic generators.
\end{proof}

The hypothesis of Theorem~\ref{thm:local-minimum} can be checked directly
in two cases: over an Artinian local base and over a one-dimensional
domain. Over a nonlocal Artinian base, part~(3) of the next corollary
obtains the least reflexively dense subcategory by decomposing the base
into local rings.
For a one-dimensional domain $R$ with fraction field $K$, we write
$\Lambda_K=\Lambda\otimes_RK$ for the \emph{generic algebra} of $\Lambda$.

\begin{corollary}\label{cor:local-cases}
Let $R$ be a commutative Noetherian ring and $\Lambda\ne0$ a module-finite
$R$-algebra.
\begin{enumerate}
\item If $R$ is an Artinian local ring, then $\Lambda$ satisfies the
 hypothesis of Theorem~\ref{thm:local-minimum}.
\item If $R$ is a one-dimensional henselian local domain with fraction
 field $K$, then $\Lambda$ satisfies the hypothesis of
 Theorem~\ref{thm:local-minimum} if and only if $\Lambda_K=0$ or
 $\domdim\Lambda_K\ge2$.
\item If $R$ is Artinian and $\Lambda$ is basic, write $R=\prod_jR_j$ with
 $R_j$ local and $\Lambda_j=R_j\otimes_R\Lambda$, and let $e\in\Lambda$ be the
 sum of the idempotents $\emin$ of the nonzero $\Lambda_j$. Then $\add(e\Lambda)$
 is the least element of $\rd(\refl\Lambda)$, and
 $e\Lambda e\cong\prod_j(\Lambda_j)_{\min}$ is the unique basic
 reflexive-minimal algebra in the reflexive equivalence class of $\Lambda$.
\end{enumerate}
\end{corollary}

\begin{proof}
\textup{(1)} An Artinian local ring is henselian and has no nonmaximal
prime.

\noindent\textup{(2)} The only nonmaximal prime of $R$ is $(0)$, and
$\Lambda_{(0)}=\Lambda_K$.

\noindent\textup{(3)} The ring $\Lambda$ is the product of the
$R_j$-algebras $\Lambda_j$. Since $R$-linear functors commute with the
idempotents of $R$, the category $\refl\Lambda$, its reflexively dense
subcategories and its $R$-linear equivalences are products over the
factors. Apply Theorem~\ref{thm:local-minimum}(3) to each nonzero
$\Lambda_j$, using (1).
\end{proof}

For algebras that are free over a discrete valuation ring, the computation
of $\Iref(\Lambda)$ simplifies as follows.

\begin{corollary}\label{cor:dvr}
Let $R$ be a henselian discrete valuation ring with uniformizer $\pi$ and
fraction field $K$. Let $\Lambda$ be a nonzero basic $R$-algebra that is finite
free as an $R$-module, and assume $\domdim\Lambda_K\ge2$.
Then Theorem~\ref{thm:local-minimum} applies, and $\Iref(\Lambda)$ is the
set of indices $i$ such that $S_i$ occurs in the right socle or $L_i$
occurs in the left socle of $\Lambda/\pi\Lambda$.
In particular, these conclusions hold if $\Lambda_K$ is self-injective.
\end{corollary}

\begin{proof}
For a simple right $\Lambda$-module $S$, we have $\pi S=0$ and
$\Hom_\Lambda(S,\Lambda)=0$, since $\pi$ is regular on $\Lambda$.
Multiplication by $\pi$ also kills $\Ext^1_\Lambda(S,\Lambda)$.
Applying $\Hom_\Lambda(S,-)$ to
$0\to\Lambda\xrightarrow{\pi}\Lambda\to\Lambda/\pi\Lambda\to0$ gives
\begin{equation}\label{eq:dvr-simple-test}
\Hom_\Lambda(S,\Lambda)=0,\qquad
\Ext^1_\Lambda(S,\Lambda)\cong
\Hom_{\Lambda/\pi\Lambda}(S,\Lambda/\pi\Lambda).
\end{equation}
Apply the same argument to left modules. Thus the four Hom and $\Ext^1$
conditions defining $\Iref(\Lambda)$ reduce to the socle conditions in the
statement. Since $\Lambda$ is nonzero and free, $\Lambda_K\ne0$, and
Theorem~\ref{thm:local-minimum} applies by
Corollary~\ref{cor:local-cases}(2). A self-injective algebra has
dominant dimension at least two.
\end{proof}

In the following example, Corollary~\ref{cor:dvr} selects every index,
so a nonlocal order is its own reflexive-minimal algebra.

\begin{example}\label{ex:dvr-order}
Let $R,\pi,K$ be as in Corollary~\ref{cor:dvr}, and put
\[
\Lambda=\begin{bmatrix}R&R\\ \pi R&R\end{bmatrix}.
\]
Then $\Lambda$ is basic and finite free of rank four over $R$, and
$\Lambda_K=M_2(K)$ is semisimple. The algebra $\Lambda/\pi\Lambda$ is the
radical-square-zero algebra of the oriented two-cycle: the classes of
$E_{12}$ and $\pi E_{21}$ give the arrows. Both right simple modules
occur in its socle, so $\Iref(\Lambda)=\{1,2\}$ and
$\Lambda_{\min}=\Lambda$.
\end{example}

The next example gives two algebras with semisimple generic algebras which
are reflexively equivalent but not Morita equivalent.

\begin{example}\label{ex:dvr-pair}
Let $R,\pi,K$ be as in Corollary~\ref{cor:dvr}, with residue field
$\kappa$. Put
\[
\Lambda=R[u]/(u^2-\pi u),\qquad X=\Lambda/(u),\qquad
\Gamma=\End_\Lambda(\Lambda\oplus X).
\]
The algebra $\Lambda$ is local and finite free of rank two over $R$,
and $\Lambda_K\cong K\times K$, so Theorem~\ref{thm:local-minimum} applies.
Since $\Lambda$ is local, its only idempotents are $0$ and $1$. Hence
$\Lambda$ is reflexive-minimal and $\Lambda_{\min}=\Lambda$.
Moreover,
\[
\Hom_\Lambda(X,\Lambda)=R(u-\pi),\qquad
\Hom_\Lambda(\Lambda,X)\cong R,\qquad \End_\Lambda(X)\cong R.
\]
Consequently $\Gamma$ is finite free of rank five over $R$, and
$\Gamma_K\cong M_2(K)\times K$, which is semisimple.
Put $\Delta=\Lambda/\pi\Lambda=\kappa[u]/(u^2)$, so that $X/\pi X=\kappa$.
Each of the four $R$-modules $\Hom_\Lambda(X,\Lambda)$,
$\Hom_\Lambda(\Lambda,X)$, $\End_\Lambda(X)$ and
$\End_\Lambda(\Lambda)=\Lambda$ is free, and reduction modulo $\pi$ maps
it isomorphically onto the corresponding Hom space over $\Delta$. For
$\End_\Lambda(\Lambda)$ this is $\Lambda/\pi\Lambda=\Delta$. The other
three modules have rank one, the corresponding Hom spaces over $\Delta$
are one-dimensional, and the generators reduce to nonzero maps; for
instance, $u-\pi$ reduces to the embedding $\kappa\to\Delta$ with image
$\kappa u$. Hence
\[
\Gamma/\pi\Gamma\cong\End_\Delta(\Delta\oplus\kappa).
\]
The algebra $\Gamma/\pi\Gamma$ is basic, and $\pi$ lies in the radical of
$\Gamma$, so $\Gamma$ is basic. Label the summands $\Lambda$ and $X$ by $1$ and $2$. As in
Example~\ref{ex:dual-numbers}, over any field, the right and left regular
modules of $\End_\Delta(\Delta\oplus\kappa)$ embed into sums of copies of
the indecomposable projective-injective module at $1$, so both socles are
sums of copies of the simple module at $1$.
Corollary~\ref{cor:dvr} therefore gives
\[
\Iref(\Gamma)=\{1\},\qquad
\Gamma_{\min}=e_1\Gamma e_1\cong\Lambda=\Lambda_{\min}.
\]
Thus Theorem~\ref{thm:local-minimum}(5) gives
$\refl\Gamma\simeq\refl\Lambda$. The algebras $\Lambda$ and $\Gamma$
have one and two simple modules, respectively, so they are not Morita
equivalent.
\end{example}

\begin{example}\label{ex:nonsemisimple-generic}
Theorem~\ref{thm:local-minimum} also applies, by
Corollary~\ref{cor:local-cases}(2), when the generic algebra is not
semisimple. For $R=\kfield[[t]]$ and
$\Lambda=R[\varepsilon]/(\varepsilon^2)$, the generic algebra
$\kfield((t))[\varepsilon]/(\varepsilon^2)$ is self-injective, so its
minimal injective coresolution is $0\to\Lambda_K\to\Lambda_K\to0$ and
$\domdim\Lambda_K\ge2$.
The algebra $\Lambda$ is local, so it is reflexive-minimal.
\end{example}

\subsection{Nonexistence of least and minimal reflexively dense subcategories}
\label{subsec:nonexistence}

We show that the hypothesis of Theorem~\ref{thm:local-minimum} cannot be
omitted, and that minimal reflexively dense subcategories need not exist.
For the regular local ring $R=\kfield[[x,y,z]]$ of dimension three,
$\rd(\refl R)$ has distinct minimal elements and no least element.

\begin{example}\label{ex:no-least-ring}
Let $R=\kfield[[x,y,z]]$ and $M=\operatorname{coker}(R\xrightarrow{(x,y,z)^t}R^3)$.
The module $M$ has depth two and is free away from the maximal ideal.
Thus it satisfies Serre's condition $\operatorname{depth} M_{\mathfrak p}\ge
\min\{2,\dim R_{\mathfrak p}\}$ at every prime $\mathfrak p$, which
characterizes reflexivity over a normal domain \cite[Section~2]{IR}. It has rank two and needs three generators, hence is not free.
It is indecomposable: an endomorphism lifts to a matrix $T$ with
$T(x,y,z)^t=b(x,y,z)^t$ for some $b\in R$. Comparing linear terms gives
$T\bmod\mathfrak m=(b\bmod\mathfrak m)I_3$. Thus the endomorphism or one minus that endomorphism is surjective and hence invertible. Therefore $\End_R(M)$ is local.

We use the following results of Iyama and Reiten for a module-finite
algebra $\Lambda$ over a normal Noetherian domain $R$, where a finite
$\Lambda$-module is called reflexive over $R$ if it is reflexive as an
$R$-module \cite[Proposition~2.4]{IR}. First, $\Hom_\Lambda(X,Y)$ is
reflexive over $R$ for finite $\Lambda$-modules $X$ and $Y$ with $Y$ reflexive
over $R$. Second, suppose that $\Lambda$ is reflexive over $R$, and let $N$ be
a finite $\Lambda$-module, reflexive over $R$, such that $N_{\mathfrak p}$ is a
progenerator over $\Lambda_{\mathfrak p}$ for every prime $\mathfrak p$ of
height one. Then $\Hom_\Lambda(N,-)$ is an equivalence from the finite
$\Lambda$-modules reflexive over $R$ to the finite
$\End_\Lambda(N)$-modules reflexive over $R$, and if
$\Hom_R(\Lambda,R)\cong\Lambda$ as $\Lambda$-bimodules, then the same holds
for $\End_\Lambda(N)$.

Let $N$ be a nonzero reflexive $R$-module, and put $\Gamma=\End_R(N)$.
We apply these results with $\Lambda=R$. The $R$-module $\Gamma$ is
reflexive by the first result. For each prime $\mathfrak p$ of
height one, $N_{\mathfrak p}$ is a nonzero finite torsionfree module over the
discrete valuation ring $R_{\mathfrak p}$, hence free and a progenerator.
Thus $\Hom_R(N,-)$ is an equivalence from $\refl R$ to the category of
finite $\Gamma$-modules which are reflexive over $R$, and
$\Hom_R(\Gamma,R)\cong\Gamma$ as $\Gamma$-bimodules. This bimodule
isomorphism and adjunction give natural isomorphisms
\[
\Hom_\Gamma(X,\Gamma)\cong\Hom_\Gamma(X,\Hom_R(\Gamma,R))\cong\Hom_R(X,R)
\]
for right and for left $\Gamma$-modules $X$, so a finite $\Gamma$-module
is reflexive over $\Gamma$ if and only if it is reflexive over $R$. Thus
$\Hom_R(N,-)\colon\refl R\to\refl\Gamma$ is an equivalence. It
identifies $\add N$ with $\proj\Gamma$, so $\add N$ is reflexively dense
by Lemma~\ref{lem:density-basic}(3),(5). Taking $N=R$ and $N=M$ gives
the reflexively dense subcategories $\add R$ and $\add M$. Each is minimal since its
generator has local endomorphism ring, and their intersection is zero.
Thus $\rd(\refl R)$ has no least element.
On the level of algebras, $R$ and $\End_R(M)$ are reflexively equivalent
local algebras, hence basic, and reflexive-minimal because their only
idempotents are $0$ and $1$. They are not isomorphic, since $\End_R(M)$
has rank four over $R$. Hence they are not Morita equivalent, and the
reflexive equivalence class of $R$ has no least Morita equivalence class.
The hypothesis of Theorem~\ref{thm:local-minimum} fails at a prime
$\mathfrak p$ of height one: the ring $R_{\mathfrak p}$ is a discrete
valuation ring, and $\refl R_{\mathfrak p}$ consists of the finite free
modules. This category is not abelian,
since multiplication by a uniformizer is both monic and epic there but
is not invertible; so $\domdim R_{\mathfrak p}<2$ by
Proposition~\ref{prop:abelian-ref}.
\end{example}

In Example~\ref{ex:no-least-ring} minimal reflexively dense
subcategories exist but are not unique. In the next example, whose proof
is given in Appendix~\ref{sec:nilpotent}, they do not exist at all.

\begin{example}\label{ex:nilpotent-boundary}
Let $\EE$ be the category of finite-dimensional $\kfield[t]$-modules on
which $t$ acts nilpotently, put $M_s=\kfield[t]/(t^s)$, and for
$T\subseteq\mathbb N_{>0}$ put $\CC_T=\add\{M_s\mid s\in T\}$.
By Theorem~\ref{thm:nilpotent}(1) and~(3), the reflexively dense
subcategories of $\EE$ are exactly the $\CC_T$ with $T$ unbounded, and
$\rd(\EE)$ has no minimal element. Since $\EE\simeq\refl\CC_T$ for unbounded
$T$, the category $\EE$ is a Hom-finite reflexive completion without a
minimal reflexively dense subcategory.
\end{example}

\section{Finite reflexive type and reflexive-rigid algebras}
\label{sec:rigid}

For a basic finite-dimensional $\kfield$-algebra $A$, Theorem~\ref{thm:least}(1)
identifies $\add(\emin A)$ as the least element of $\rd(\refl A)$, and the
greatest element is $\refl A$ itself (Lemma~\ref{lem:density-basic}(1)).
The least element always has an additive generator. We now determine when
the greatest element $\refl A$ has one.
This relates finite reflexive type to
reflexive-rigidity and to the number of Morita equivalence classes within a reflexive
equivalence class. Throughout this section algebras are finite-dimensional
over $\kfield$, and categories and equivalences are $\kfield$-linear.
The categories under consideration are Hom-finite.

\subsection{Finite reflexive type}
\label{subsec:finite-reflexive-type}

For a finite-dimensional $\kfield$-algebra $A$, we show that $\refl A$ has an
additive generator if and only if there are finitely many Morita equivalence classes
of finite-dimensional $\kfield$-algebras reflexively equivalent to $A$.

\begin{definition}\label{def:finite-reflexive-type}
An algebra $A$ has \emph{finite reflexive type} if $\ind(\refl A)$ is
finite, equivalently, by Proposition~\ref{prop:generator}(2), if $\refl A$
has an additive generator.
\end{definition}

\begin{proposition}\label{prop:top}
Let $A$ be a finite-dimensional $\kfield$-algebra. The following are equivalent.
\begin{enumerate}
\item $A$ has finite reflexive type.
\item There are finitely many Morita equivalence classes of finite-dimensional
 algebras reflexively equivalent to $A$.
\item The set
 \[
 \{\,|\ind(\proj B)|\mid B\text{ is finite-dimensional},
       \ \refl B\simeq\refl A\,\}
 \]
 is bounded.
\item $A$ is reflexively equivalent to a reflexive-rigid finite-dimensional
 algebra.
\end{enumerate}
When these conditions hold, the algebra in \textup{(4)} is unique up to
Morita equivalence, and one may take $\End_A(M)$ for any $M$ with
$\add M=\refl A$.
\end{proposition}

\begin{proof}
\noindent$\textup{(1)}\ \Rightarrow\ \textup{(2)}$:
Put $\EE=\refl A$. Under an equivalence $\refl B\simeq\EE$, the image
of $\proj B$ is the additive closure of a subset of the finite set
$\ind\EE$. There are finitely many such subcategories, and each of their
additive equivalence classes determines a Morita equivalence class of $B$.

\noindent$\textup{(2)}\ \Rightarrow\ \textup{(3)}$:
The number $|\ind(\proj B)|$ is the number of simple $B$-modules up to
isomorphism, and is Morita invariant.

\noindent$\textup{(3)}\ \Rightarrow\ \textup{(1)}$:
Suppose that $\ind(\refl A)$ is infinite. For each $m\ge1$, choose
pairwise nonisomorphic indecomposable nonprojective reflexive modules
$X_1,\ldots,X_m$. By Corollary~\ref{cor:enlargement},
\[
B_m=\End_A(A\oplus X_1\oplus\cdots\oplus X_m)
\]
is reflexively equivalent to $A$. Its indecomposable projectives
correspond to the distinct indecomposable summands of
$A\oplus X_1\oplus\cdots\oplus X_m$, so
$|\ind(\proj B_m)|=|\ind(\proj A)|+m$, contradicting \textup{(3)}.

\noindent$\textup{(1)}\ \Rightarrow\ \textup{(4)}$:
Take $M$ with $\add M=\refl A$ and put $\Gamma=\End_A(M)$.
Proposition~\ref{prop:generator} gives
$\refl\Gamma=\proj\Gamma\simeq\refl A$.

\noindent$\textup{(4)}\ \Rightarrow\ \textup{(1)}$:
If $\refl B=\proj B$ and $\refl B\simeq\refl A$, then
$\ind(\refl A)$ is finite.

For uniqueness, two reflexive-rigid algebras $B$ and $B'$ in the class satisfy
$\proj B\simeq\refl A\simeq\proj B'$, so they are Morita equivalent.
\end{proof}

Proposition~\ref{prop:top} gives the following bijection for
finite-dimensional $\kfield$-algebras, analogous to the categorical bijection in
Corollary~\ref{cor:category-correspondence}.

\begin{corollary}\label{cor:finite-correspondence}
There is a bijection
\[
\frac{\left\{\begin{array}{c}
\text{finite-dimensional $\kfield$-algebras}\\
\text{of finite reflexive type}
\end{array}\right\}}{\text{reflexive equivalence}}
\ \longleftrightarrow\
\frac{\left\{\begin{array}{c}
\text{finite-dimensional}\\
\text{reflexive-rigid algebras}
\end{array}\right\}}{\text{Morita equivalence}}.
\]
It sends the reflexive equivalence class of $A$ to the Morita equivalence class of
$\End_A(M)$, where $\add M=\refl A$. Its inverse sends a reflexive-rigid algebra to its reflexive
equivalence class.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:top} shows that each class on the left contains
exactly one Morita equivalence class of reflexive-rigid algebras. Every reflexive-rigid algebra
has finite reflexive type, since its reflexive modules are projective.
\end{proof}

By Theorem~\ref{thm:main-algebra}, the classes on the left can also be
identified with the isomorphism classes of basic reflexive-minimal
algebras of finite reflexive type. Starting with a reflexive-rigid algebra
$\Gamma$, this identification gives $\rmin{\Gamma}$; see
Example~\ref{ex:dual-numbers}.

Hanihara \cite[Remark~6.10]{Han} asks for categorical characterizations of
categories of reflexive modules. For categories with finitely many indecomposable objects up to isomorphism,
Theorem~\ref{thm:idempotent} gives the following criterion.

\begin{corollary}\label{cor:finite-realization}
Let $\CC$ be a Hom-finite $\kfield$-linear category with finitely many
indecomposable isomorphism classes, choose an additive generator $G$,
and put $\Gamma=\End_\CC(G)$. The following are equivalent.
\begin{enumerate}
\item $\CC\simeq\refl A$ for some finite-dimensional $\kfield$-algebra $A$.
\item $\CC$ is reflexive-rigid.
\item $\Gamma$ is reflexive-rigid.
\end{enumerate}
\end{corollary}

\begin{proof}
\noindent$\textup{(1)}\ \Rightarrow\ \textup{(2)}$:
Apply Theorem~\ref{thm:idempotent} and
Lemma~\ref{lem:ref-basic}(3).

\noindent$\textup{(2)}\ \Leftrightarrow\ \textup{(3)}$:
The equivalence $\CC\simeq\proj\Gamma$ identifies the Yoneda functor
of $\CC$ with the inclusion $\proj\Gamma\subseteq\refl\Gamma$, as in
Proposition~\ref{prop:generator}(1).

\noindent$\textup{(3)}\ \Rightarrow\ \textup{(1)}$:
Take $A=\Gamma$, since $\CC\simeq\proj\Gamma=\refl\Gamma$.
\end{proof}

\subsection{Reflexive equivalence classes consisting of one Morita equivalence class}
\label{subsec:single-class}

We determine when every algebra reflexively equivalent to $A$ is Morita
equivalent to $A$. For a basic algebra $A$, the least element of $\rd(\refl A)$ is
$\add(\emin A)$ by Theorem~\ref{thm:least}(1), and the greatest is $\refl A$ by
Lemma~\ref{lem:density-basic}(1). We show that the reflexive equivalence
class of $A$ is a single Morita equivalence class exactly when
\[
\add(\emin A)=\proj A=\refl A,
\]
that is, when $A$ is both reflexive-minimal and reflexive-rigid.

\begin{theorem}\label{thm:morita-rigid}
Let $A$ be a basic finite-dimensional $\kfield$-algebra with simple modules indexed
by $\{1,\ldots,n\}$.  The following conditions are equivalent.
\begin{enumerate}
\item Every finite-dimensional $\kfield$-algebra reflexively equivalent to $A$ is
  Morita equivalent to $A$.
\item The poset $\rd(\refl A)$ has exactly one element.
\item $\refl A=\proj A$ and $\Iref(A)=\{1,\ldots,n\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\noindent$\textup{(3)}\ \Rightarrow\ \textup{(2)}$: Since $\Iref(A)=\{1,\ldots,n\}$, $\proj A$ is the
least element of $\rd(\refl A)$ by Theorem~\ref{thm:least}(1), and since
$\refl A=\proj A$ it is also the greatest element.

\noindent$\textup{(2)}\ \Rightarrow\ \textup{(1)}$: Let $F\colon\refl B\to\refl A$ be an equivalence.  By
Lemma~\ref{lem:density-basic}(3) and~(5), $\add F(B)\in\rd(\refl A)$,
hence $\add F(B)=\proj A$. Thus
$\proj B\simeq\proj A$, and $B$ is Morita equivalent to $A$.

\noindent$\textup{(1)}\ \Rightarrow\ \textup{(3)}$: If $X$ is an indecomposable nonprojective reflexive
$A$-module, then $\End_A(A\oplus X)$ is reflexively equivalent to $A$ by
Corollary~\ref{cor:enlargement} and has $n+1$ simple modules, so it is not
Morita equivalent to $A$.  If $\Iref(A)\ne\{1,\ldots,n\}$,
then $\Amin$ is reflexively equivalent to $A$ by Theorem~\ref{thm:corner} and
has fewer than $n$ simple modules, so it is not Morita equivalent to $A$.
\end{proof}

\begin{corollary}\label{cor:single-class}
Let $A$ be a finite-dimensional $\kfield$-algebra. Every
finite-dimensional $\kfield$-algebra reflexively equivalent to $A$ is
Morita equivalent to $A$ if and only if $\Amin$ is reflexive-rigid.
\end{corollary}

\begin{proof}
The algebras $A$ and $\Amin$ have the same reflexive equivalence class,
and $\Iref(\Amin)$ consists of all indices of its simple modules by Corollary~\ref{cor:minimal}(4).
Apply Theorem~\ref{thm:morita-rigid}.
\end{proof}

For a local algebra $A$ we have $\Iref(A)=\{1\}$ by
Corollary~\ref{cor:minimal}(1),(3), so the reflexive equivalence class of $A$ is a
single Morita equivalence class exactly when $\refl A=\proj A$.

\subsection{Algebras whose reflexive modules are projective}
\label{subsec:ref-proj}

We turn to structural conditions for reflexive-rigidity.
A module $M$ is a \emph{second syzygy} if there is an exact sequence
$0\to M\to P_1\to P_0$ with $P_0,P_1$ projective.  Every reflexive module is
a second syzygy: if $Q_1\to Q_0\to M^*\to0$ is a projective presentation of
the left module $M^*$, then $0\to M^{**}\to Q_0^*\to Q_1^*$ is exact.  If
$\gl A\le2$, then every second syzygy is projective, and therefore
$\refl A=\proj A$.
The converse holds under the following assumption on the injective envelope
of the regular module.

\begin{proposition}\label{prop:qf3}
Let $A$ be a finite-dimensional $\kfield$-algebra such that the injective envelope of
the left regular module ${}_AA$ is projective.  Then every second syzygy is
reflexive.  Consequently $\refl A=\proj A$ if and only if $\gl A\le2$.
\end{proposition}

\begin{proof}
Let $I$ be the injective envelope of ${}_AA$.  For every $X\in\mod A$ there
is an isomorphism
\begin{equation}\label{eq:hom-tor}
\Hom_{A^{\op}}(\Ext^2_A(X,A),I)\cong\Tor_2^A(X,I).
\end{equation}
Indeed, let $P_\bullet$ be a projective resolution of $X$.  Since $I$ is
injective, $\Hom_{A^{\op}}(-,I)$ is exact, so the left side is the second
homology of $\Hom_{A^{\op}}(P_\bullet^*,I)\cong P_\bullet\otimes_AI$.  As $I$
is projective, the right side of \eqref{eq:hom-tor} vanishes, and since $A$
embeds into $I$ we get $\Hom_{A^{\op}}(\Ext^2_A(X,A),A)=0$.

Now let $0\to M\xrightarrow{i}P_1\xrightarrow{f}P_0$ be exact with $P_0,P_1$
projective, and put $X=\Cokernel f$ and $N=\Image f$.  Applying $(-)^*$ to
$0\to M\to P_1\to N\to0$ gives an exact sequence
\[
P_1^*\xrightarrow{i^*}M^*\to\Ext^1_A(N,A)\to0,
\]
and $\Ext^1_A(N,A)\cong\Ext^2_A(X,A)$.  Applying $(-)^*$ again, we see that the
kernel of $i^{**}\colon M^{**}\to P_1^{**}$ is isomorphic to
$\Hom_{A^{\op}}(\Ext^2_A(X,A),A)$, which is zero.  As
$f^{**}i^{**}=0$ and the evaluations of $P_0$ and $P_1$ are isomorphisms,
$i^{**}$ induces an injective map $\theta\colon M^{**}\to\Kernel f=M$, and
naturality of evaluation gives $\theta\delta_M=1_M$.  Hence $\theta$ is
bijective, and so is $\delta_M$.

Thus $\refl A$ is the category of second syzygies.  If $\gl A>2$, choose
$X$ with projective dimension at least three; then the second syzygy of $X$
in a minimal projective resolution is reflexive and not projective.
\end{proof}

The first assertion of Proposition~\ref{prop:qf3} also follows from
\cite[Lemma~3.8]{Han}, which shows that every second syzygy is reflexive
if $\Hom_{A^{\op}}(\Ext^2_A(X,A),A)=0$ for all $X\in\mod A$; the first
paragraph of the proof verifies this condition.

\begin{corollary}\label{cor:nakayama}
Let $A$ be a Nakayama algebra.  Then $\refl A=\proj A$ if and only if
$\gl A\le2$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:qf3} it suffices to show that the injective
envelope $I$ of an indecomposable projective left module $Ae_i$ is
projective.  Since $Ae_i$ is uniserial, it has a simple socle and $I$ is
indecomposable.  Indecomposable injective left modules are of the form
$D(e_jA)$, and $e_jA$ is uniserial, so $I$ is uniserial and has a projective
cover $p\colon Q\to I$ with $Q$ indecomposable.  Let $U=p^{-1}(Ae_i)$.  The
restriction $U\to Ae_i$ is surjective, hence split, and $U$ is uniserial,
hence indecomposable.  As $Ae_i\ne0$, the map $U\to Ae_i$ is an isomorphism.
Its kernel is $\Kernel p$, so $p$ is injective and $I\cong Q$ is projective.
\end{proof}

The following example combines Corollary~\ref{cor:nakayama} with
Theorem~\ref{thm:morita-rigid}.

\begin{example}\label{ex:A3}
Let $A=\kfield(1\xrightarrow{a}2\xrightarrow{b}3)/(ab)$.
Its indecomposable right projectives are
\[
\substack{1\\2},\qquad \substack{2\\3},\qquad 3.
\]
This is a Nakayama algebra of global dimension two, so
$\refl A=\proj A$ by Corollary~\ref{cor:nakayama}.
The right socle contains $S_2,S_3$, and the left socle contains $L_1$.
Hence $\Iref(A)=\{1,2,3\}$, and Theorem~\ref{thm:morita-rigid} shows
that every algebra reflexively equivalent to $A$ is Morita equivalent to $A$.
\end{example}

Without the assumption of Proposition~\ref{prop:qf3}, global dimension does
not decide whether $\refl A=\proj A$. The following example occurs in
\cite[Discussion~4.2]{Asg}; its reflexive-rigidity also follows from
\cite[Corollaries~2.5 and~3.3]{Ram}.

\begin{example}\label{ex:local-radical-square-zero}
Let $A=\kfield[x,y]/(x,y)^2$, with radical $J$ spanned by $x$ and $y$.  Then
$\gl A=\infty$, since the first syzygy of $\kfield$ is $J\cong\kfield^2$.  Let
$M$ be a reflexive $A$-module.  It is a second syzygy, so
$M\cong M'\oplus P$ with $P$ projective and $M'$ the second syzygy of some
module in a minimal projective resolution. Then $M'$ is contained in the
radical of the projective module in degree one. Since $J^2=0$, we have
$M'J=0$. If $M'\ne0$, then $\kfield$ is
a direct summand of $M$ and hence reflexive.  But the left module
$\kfield^*\cong\soc({}_AA)=J$ is isomorphic to $\kfield^2$, so $\kfield^{**}\cong\Hom_{A^{\op}}(\kfield,A)^{2}$
has dimension four.  Hence $M'=0$ and $\refl A=\proj A$.  As $A$ is local, the
reflexive equivalence class of $A$ is a single Morita equivalence class, by
Corollaries~\ref{cor:minimal}(3) and~\ref{cor:single-class}. The algebra $A$
does not satisfy the hypothesis of Proposition~\ref{prop:qf3}: since
$\soc({}_AA)=J$ has dimension two, $A$ is not self-injective, so the
indecomposable injective left module $D(A_A)$ is not projective, and the
injective envelope of ${}_AA$ is a direct sum of copies of $D(A_A)$.
\end{example}

Ramras asked when every finitely generated reflexive module over a two-sided
Noetherian ring is projective; see Huang and Qin \cite[Section~4]{HQ} for this question
and its homological reformulations. For split local algebras with radical
cube zero, Ringel and Zhang \cite{RZ} give necessary conditions for the
existence of nonprojective reflexive modules. Ringel \cite{Rin} characterizes
the existence of such modules for local algebras of dimension six with
radical cube zero over an algebraically closed field.
For finite-dimensional $\kfield$-algebras, Ramras's question takes the following form.

\begin{problem}\label{prob:ref-proj}
Characterize the finite-dimensional $\kfield$-algebras $A$ with $\refl A=\proj A$.
\end{problem}

By Corollary~\ref{cor:finite-correspondence}, a classification in
Problem~\ref{prob:ref-proj}, up to Morita equivalence, classifies algebras
of finite reflexive type up to reflexive equivalence. For a given algebra $A$,
constructing the corresponding reflexive-rigid algebra requires an additive
generator of $\refl A$. This leads to a separate recognition problem.

\begin{problem}\label{prob:finite-reflexive-type}
Find structural criteria for a finite-dimensional $\kfield$-algebra $A$ to have
finite reflexive type, and methods for constructing an additive generator
of $\refl A$ when $A$ has finite reflexive type.
\end{problem}

\appendix
\section{Nilpotent modules and nonexistence of minimal elements}
\label{sec:nilpotent}

We prove the theorem used in Example~\ref{ex:nilpotent-boundary}, which
shows that a Hom-finite reflexive completion need not have a minimal
reflexively dense subcategory. Let $\EE$, $M_s$ and $\CC_T$ be as in that
example.

\begin{theorem}\label{thm:nilpotent}
Let $\EE$ and $\CC_T$ be as above.
\begin{enumerate}
\item The reflexively dense subcategories of $\EE$ are exactly the subcategories
  $\CC_T$ with $T$ unbounded.
\item Every category $\CC$ with $\refl\CC\simeq\EE$ is equivalent to
  $\CC_T$ for exactly one unbounded set $T$.
\item The poset $\rd(\EE)$ has no minimal element.
\end{enumerate}
\end{theorem}

\begin{proof}
\textup{(1)} Let $T$ be unbounded. We verify the hypotheses of
Proposition~\ref{prop:density}(2) for $\VV=\EE$ and
$\CC=\CC_T$.  Kernels exist since $\EE$ is abelian.

To see that $\Phi_\CC$ is fully faithful, let $Y,Z\in\EE$ and choose $l\in T$
with $t^lY=0=t^lZ$.  Evaluation at $1$ identifies $\EE(M_l,Y)$ with $Y$ and
$\EE(M_l,Z)$ with $Z$.  A morphism $\theta\colon\Phi_\CC(Y)\to\Phi_\CC(Z)$ therefore gives
a linear map $g=\theta_{M_l}\colon Y\to Z$, which is $\kfield[t]$-linear by
naturality with respect to multiplication by $t$ on $M_l$.  For $s\in T$
choose $l'\in T$ with $l'\ge l$ and $l'\ge s$.  Naturality with respect to
the surjections $M_{l'}\to M_l$ and $M_{l'}\to M_s$ shows that
$\theta_{M_s}(f)=g\circ f$ for every $f\colon M_s\to Y$. Hence
$\theta=\Phi_\CC(g)$, and $\Phi_\CC$ is full; it is faithful because $\Phi_\CC(Y)(M_l)\cong Y$.  The
duality $D$ preserves $\EE$ and $\CC_T$, since $DM_s\cong M_s$, and
$\EE(Y,X)\cong\EE(DX,DY)$ identifies $\Phi^\CC(Y)$ with $\Phi_\CC(DY)$ composed
with $D$; so $\Phi^\CC$ is fully faithful as well.

Next, we prove finite presentation of $\Phi_\CC(Y)$ and $\Phi^\CC(Y)$.
For $m\ge1$ let $l$ be
the least element of $T$ with $l\ge m$.  Every morphism $M_s\to M_m$ with
$s\in T$ and $s\ge m$ factors through the surjection $M_l\to M_m$, since
$s\ge l$.  Adding a basis of $\EE(M_s,M_m)$ for the finitely many
$s\in T$ with $s<m$, we obtain a right $\CC_T$-approximation of
$M_m$, and it is surjective.  Taking direct sums, every $Y\in\EE$ has a
surjective right $\CC_T$-approximation $U_0\to Y$.  Choosing a right
$\CC_T$-approximation $U_1$ of its kernel gives an exact sequence
$P_{U_1}\to P_{U_0}\to\Phi_\CC(Y)\to0$ in $\Mod\CC_T$, so
$\Phi_\CC(Y)\in\mod\CC_T$.  Applying $D$, we see that $\Phi^\CC(Y)\in\mod\CC_T^{\op}$.
Now Proposition~\ref{prop:density}(2) shows that
$\CC_T\in\rd(\EE)$.

Conversely, let $\CC\in\rd(\EE)$.  Then $\CC=\CC_T$ for
$T=\{s\mid M_s\in\CC\}$, and $T\ne\emptyset$ since $\refl0=0$.
Suppose that $T$ is bounded, with largest element $s_0$.  Put
$R_0=\kfield[t]/(t^{s_0})$ and $X=\bigoplus_{s\in T}M_s$.  Then $\CC$ is
equivalent to $\proj\End_{R_0}(X)$, and $X$ has $M_{s_0}=R_0$ as a direct
summand.  Since $R_0$ is self-injective, all finite $R_0$-modules are reflexive by
Lemma~\ref{lem:ref-basic}(4), and
Corollary~\ref{cor:enlargement} gives
$\refl\CC\simeq\refl\End_{R_0}(X)\simeq\refl R_0=\mod R_0$, which has only
$s_0$ indecomposable objects, contradicting $\refl\CC\simeq\EE$.

\noindent\textup{(2)} A category $\CC$ with $\refl\CC\simeq\EE$ is equivalent to a
reflexively dense subcategory of $\EE$ by Lemma~\ref{lem:density-basic}(1) and~(3), hence to some
$\CC_T$ with $T$ unbounded.  The set $T$ is determined by the
equivalence class of $\CC_T$, since $\dim_\kfield\End(M_s)=s$.

\noindent\textup{(3)} Removing one element from an unbounded set leaves it unbounded.
\end{proof}

\end{document}